\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{b11cd0f23b0d199c4f5fc690dfa9c0ba9a7ef073d820742a86e46d9f24d81d4e}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Zp}[1]{\mathbb Z_{#1}}
\newcommand{\Fp}[1]{\mathbb F_{#1}}
\newcommand{\card}[1]{\lvert #1\rvert}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Sub}{Sub}
\DeclareMathOperator{\Stab}{Stab}

\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\nil}{nil}
\DeclareMathOperator{\spn}{span}

\newcommand{\Kv}{K_0(\mathrm{Var}_k)}
\newcommand{\Lef}{\mathbb L}
\newcommand{\Mk}{M_k}
\newcommand{\Fil}[1]{F^{#1}}
\newcommand{\Mhat}{\widehat M_k}
\newcommand{\loc}{\iota}
\newcommand{\cmap}{\kappa}
\newcommand{\cls}[1]{[#1]}
\newcommand{\ES}[1]{E_{#1}}
\newcommand{\XS}[1]{X_{#1}}

\newcommand{\Burn}[1]{B(#1)}
\newcommand{\IZ}[1]{I_{\mathbb Z}(#1)}
\newcommand{\mrk}[1]{\operatorname{mark}_{#1}}
\newcommand{\mks}[2]{\varphi_{#1}(#2)}
\newcommand{\rea}{\mathcal R}
\newcommand{\reaL}{\mathcal R_{\mathbb L}}
\newcommand{\conj}[2]{#1^{#2}}

\newcommand{\op}[2]{\pi_{#1}(#2)}
\newcommand{\rfl}[1]{\operatorname{rev}_{#1}}
\newcommand{\oc}[2]{c_{#1,#2}}
\newcommand{\ocm}[3]{\omega_{#1,#2}(#3)}
\newcommand{\stabin}[2]{#1_{#2}}
\newcommand{\reps}[2]{\operatorname{Rep}(#1,#2)}
\newcommand{\strata}[2]{\operatorname{Str}_{#2}(#1)}
\newcommand{\sreps}[3]{\operatorname{Rep}_{#3}(#1,#2)}
\newcommand{\Mon}[2]{\operatorname{Mon}_{#1}(#2)}
\newcommand{\sig}[2]{\sigma_{#1}(#2)}
\newcommand{\aco}[2]{a_{#1}(#2)}

\newcommand{\BLW}[2]{B_{#1,#2}}
\newcommand{\TLW}[2]{T_{#1,#2}}
\newcommand{\Laur}[1]{D[\Lambda_{#1}]}
\newcommand{\LaurW}[1]{D[x_s^{\pm1} : s\notin #1]}
\newcommand{\tc}[2]{\theta_{#1,#2}}
\newcommand{\tres}[1]{\tau_{#1}}
\newcommand{\esym}[2]{e_{#1}(#2)}
\newcommand{\layer}[1]{B^{(#1)}}
\newcommand{\Sig}[1]{\Sigma_{#1}}
\newcommand{\mob}{\mu}
\newcommand{\ZD}{Z_0}
\newcommand{\WD}{\mathcal W}

\title{Uniform monic annihilators for integral permutation relations in the Grothendieck ring of varieties}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Uniform monic annihilators for permutation relations}

\hypersetup{
  pdftitle={Uniform monic annihilators for integral permutation relations in the Grothendieck ring of varieties},
  pdfauthor={Yifeng Li},
  pdfsubject={Let D/k be a finite Galois extension of fields with group G, and for a finite G-set S let X\_S be the spectrum of the k-algebra of G-equivariant maps from S to D. Let R be the ring map from the Burnside ring B(G) to the Grothendieck ring of varieties K\_0(Var\_k) sending [S] to [X\_S], and I(G) the ideal of differences [S]-[T] with Z[S] and Z[T] isomorphic as Z[G]-modules. There is a monic polynomial P with integer coefficients such that for every y in I(G), P(L)R(y) = 0 in K\_0(Var\_k) and the image of R(y) in K\_0(Var\_k)[1/L] lies in every step of the dimension filtration, where L is the class of the affine line. For u = [X\_S]-[X\_T] and u' = [X\_S']-[X\_T'], there is a monic P with P(L)u = 0 for every pair S, T with Z[S] and Z[T] isomorphic, and P(L)uu' = 0 and P(L)|G|u' = 0 for every pair S, T with Q[S] and Q[T] isomorphic and every pair S', T' with Z\_p[S'] and Z\_p[T'] isomorphic as Z\_p[G]-modules for every prime p. The classes uu' and |G|u' map to zero in the dimension completion. The results are formalised in Lean 4.},
  pdfkeywords={Grothendieck ring of varieties, Burnside ring, permutation modules, Galois descent, algebraic tori, dimension filtration, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $D/k$ be a finite Galois extension of an arbitrary field $k$ with group $G$, and for a finite
$G$-set $S$ let $\XS S$ be the spectrum of the $k$-algebra of $G$-equivariant maps $S\to D$. Write
$\rea\colon\Burn G\to\Kv$ for the ring map from the Burnside ring to the Grothendieck ring of
varieties sending $\cls S$ to $\cls{\XS S}$, and $\IZ G$ for the ideal of differences
$\cls S-\cls T$ with $\Z[S]\cong\Z[T]$ as $\Z[G]$-modules. We prove that there is a monic
$\Delta\in\Z[t]$ such that for every $y\in\IZ G$ we have $\Delta(\Lef)\rea(y)=0$ in $\Kv$ and the
image of $\rea(y)$ in $\Mk=\Kv[\Lef^{-1}]$ lies in $\Fil d$ for every $d\in\Z$, where $\Lef$ is the
class of the affine line and $F$ is the dimension filtration. For finite $G$-sets $S,T,S',T'$ put
$u=\cls{\XS S}-\cls{\XS T}$ and $u'=\cls{\XS{S'}}-\cls{\XS{T'}}$. There is a monic $\Delta\in\Z[t]$
with $\Delta(\Lef)\,u=0$ for every pair with $\Z[S]\cong\Z[T]$, and with $\Delta(\Lef)\,uu'=0$ and
$\Delta(\Lef)\,\card G\,u'=0$ in $\Kv$ for every rationally equivalent pair, $\Q[S]\cong\Q[T]$ as
$\Q[G]$-modules, and every locally integrally equivalent pair, $\Zp p[S']\cong\Zp p[T']$ as
$\Zp p[G]$-modules over the $p$-adic integers for every prime $p$. The classes $uu'$ and
$\card G\,u'$ map to zero in the completion of $\Mk$ for the dimension filtration.
The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


Let $k$ be a field, $D/k$ a finite Galois extension and $G=\Aut_k(D)$. A finite $G$-set $S$
determines the finite-dimensional $k$-algebra $\ES S$ of the maps $f\colon S\to D$ with
$f(gs)=g(f(s))$, and the variety $\XS S=\Spec\ES S$ (\cref{sec:defs-equivariant}); for a
transitive set $S=G/H$, evaluation at the coset $H$ identifies $\ES S$ with the fixed field $D^H$
(\cref{sec:defs-descent}). This paper studies the difference
\[
u=\cls{\XS S}-\cls{\XS T}
\]
of two such classes in the Grothendieck ring $\Kv$ of varieties over $k$. We study integral
equivalence of one pair, $\Z[S]\cong\Z[T]$, and products in which one pair is rationally
equivalent, $\Q[S]\cong\Q[T]$, and the other locally integrally equivalent,
$\Zp p[S']\cong\Zp p[T']$ over the ring $\Zp p$ of $p$-adic integers for every prime $p$. Three
images of $u$ are kept apart: the class $u\in\Kv$ itself, its image $\loc(u)$ in the localisation
$\Mk=\Kv[\Lef^{-1}]$ at the class $\Lef$ of the affine line (\cref{sec:defs-varieties}), and the
image $\cmap(\loc(u))$ in the completion $\Mhat$ of $\Mk$ for the dimension filtration
$(\Fil d)_{d\in\Z}$, which here is the abelian group of compatible families of residues modulo the
$\Fil d$ (\cref{def:filtration}). An element $x\in\Mk$ has $\cmap(x)=0$ exactly when
$x\in\Fil d$ for every $d\in\Z$ (\cref{sec:defs-varieties}).

The classes of zero-dimensional schemes have been studied from several sides. Lin, Shinder and
Zimmermann call two smooth projective connected varieties $X$ and $Y$ \emph{$\Lef$-equivalent} if
$\Lef^N(\cls X-\cls Y)=0$ for some $N\in\N$ \cite[p.~672]{LinShinderZimmermann}, use the term for
zero-dimensional varieties \cite[p.~673]{LinShinderZimmermann}, and ask whether
$\Lef$-equivalent zero-dimensional schemes must be isomorphic
\cite[Question~1.2(b), p.~667]{LinShinderZimmermann}; over a perfect field (their Section~2.2)
they show that $\Lef$-equivalent étale schemes have Gassmann equivalent sets of geometric points
\cite[Lemma~2.10, p.~674]{LinShinderZimmermann}. Over a field of characteristic zero, Ganz proves
that finite étale schemes of degree at most $23$ with equal classes in
$(\Mk\otimes_\Z\Q)_{\mathrm{red}}$ are isomorphic, in particular $\Lef$-equivalent ones
\cite[Theorem~D, p.~2, and Corollary~7.2, p.~12]{Ganz2026classes}, and that equal classes there
force equal marks at every hypoelementary subgroup \cite[Proposition~6.1, pp.~11--12, and the
proof of Corollary~7.2, pp.~12--13]{Ganz2026classes}. In characteristic zero or over a finite
field the subring of $\Kv$ generated by zero-dimensional varieties is isomorphic to the Burnside
ring of the absolute Galois group, the ring of its finite continuous sets
\cite[Theorem~10.3(a), p.~101, and its proof, p.~105]{Ganz2026burnside}; in characteristic zero
this is also stated by Lin, Shinder and Zimmermann \cite[(2.6) and (2.7),
p.~674]{LinShinderZimmermann}. Ganz asks whether a specified difference of classes of abelian
varieties survives multiplication by every power of $\Lef$ and whether the localisation of $\Kv$
at $\Lef$, its dimension completion and the Grothendieck ring of stacks are reduced
\cite[Question~12.1, p.~125]{Ganz2026burnside}, and he answers the three questions on reducedness
in the negative, the first question remaining open \cite[Theorem~1.1, p.~3, and Section~1.2,
p.~4]{Ganz2026monic}.

\subsection*{Results}

Write $\Burn G$ for the Burnside ring, $\cls S\in\Burn G$ for the class of a finite $G$-set, and
$\IZ G$ for the ideal of the differences $\cls S-\cls T$ with $\Z[S]\cong\Z[T]$ as
$\Z[G]$-modules (\cref{sec:defs-burnside,lem:ideal}). The realisation $\rea\colon\Burn G\to\Kv$ is
the ring map with $\rea(\cls S)=\cls{\XS S}$ (\cref{sec:defs-burnside}). The main theorem gives
one monic polynomial in $\Lef$ for the whole ideal.

\begingroup\lettered{A}
\begin{theorem}\label{thm:A}
Let $k$ be a field, $D/k$ a finite Galois extension and $G=\Aut_k(D)$. There is a monic
$\Delta\in\Z[t]$ such that for every $y\in\IZ G$ we have $\Delta(\Lef)\,\rea(y)=0$ in $\Kv$ and
$\loc(\rea(y))\in\Fil d$ for every $d\in\Z$. In particular, for all finite $G$-sets $S$, $T$ with
$\Z[S]\cong\Z[T]$ as $\Z[G]$-modules, the class $u=\cls{\XS S}-\cls{\XS T}$ satisfies
$\Delta(\Lef)\,u=0$ in $\Kv$, $\loc(u)\in\Fil d$ for every $d\in\Z$, and $\cmap(\loc(u))=0$ in
$\Mhat$.
\end{theorem}
\endgroup

The polynomial $\Delta$ depends only on $k$ and $D$; \cref{cor:uniform-group} gives one that
depends only on the abstract group $G$, and one annihilating $u$ that depends only on $\card G$. The
proof is in \cref{sec:monic-proof}. The
filtration clauses have content only for $d>0$: for $d\le0$, $\loc(\rea(y))\in\Fil d$ for every
$y\in\Burn G$, and $\loc(\cls{\XS S}-\cls{\XS T})\in\Fil d$ for all finite $G$-sets $S$, $T$.

The second result replaces integral equivalence by rational equivalence of one pair and local
integral equivalence of another.

\begingroup\lettered{B}
\begin{theorem}\label{thm:B}
Let $k$ be a field, $D/k$ a finite Galois extension, $G=\Aut_k(D)$, and $S,T,S',T'$ finite $G$-sets
with $\Q[S]\cong\Q[T]$ and $\Zp p[S']\cong\Zp p[T']$ for every prime $p$. Put
$u=\cls{\XS S}-\cls{\XS T}$ and $u'=\cls{\XS{S'}}-\cls{\XS{T'}}$ in $\Kv$. Then
\begin{enumerate}[label=(\alph*)]
\item there is a monic $\Delta_1\in\Z[t]$ with $\Delta_1(\Lef)\,(uu')=0$ in $\Kv$;
\item there is a monic $\Delta_2\in\Z[t]$ with $\Delta_2(\Lef)\,(\card G\cdot u')=0$ in $\Kv$;
\item $\cmap(\loc(uu'))=0$ in $\Mhat$;
\item $\cmap(\loc(\card G\cdot u'))=0$ in $\Mhat$;
\item there is a monic $\Delta_3\in\Z[t]$ with $\Delta_3(\Lef)\,u'^2=0$ in $\Kv$, and
$\cmap(\loc(u'^2))=0$ in $\Mhat$;
\item $\card G\cdot\cmap(\loc(u'))=0$ in $\Mhat$, and $\cmap(\loc(u'))\otimes1=0$ in
$\Mhat\otimes_\Z\Q$.
\end{enumerate}
Parts (b), (d), (e) and (f) concern only $S'$ and $T'$ and hold without the hypothesis on $S$ and
$T$.
\end{theorem}
\endgroup

The proof in \cref{sec:cyclic-proof} shows that $(\cls S-\cls T)(\cls{S'}-\cls{T'})$
and $\card G\,(\cls{S'}-\cls{T'})$ lie in $\IZ G$ (\cref{prop:product,prop:group-order}), so that
one monic polynomial that annihilates $u$ for every integrally equivalent pair serves as
$\Delta_1$ and as $\Delta_2$ for all such quadruples at once. In the terminology of Sutherland, transitive $G$-sets $G/H_1$, $G/H_2$ with
$\Zp p[G/H_1]\cong\Zp p[G/H_2]$ for every prime $p$ come from \emph{locally integrally equivalent}
subgroups \cite[Definition~3.2, p.~10]{Sutherland2021}; for each $p$ this isomorphism is
characterised by the marks at the $p$-hypoelementary subgroups
\cite[Proposition~3.1, p.~10]{Sutherland2021}, and locally integrally equivalent subgroups need
not be integrally equivalent, the least transitive degree of such a pair being $32$
\cite[Section~4.3, pp.~16--18]{Sutherland2021}.

\subsection*{Comparison with earlier work}

The direct predecessor is Ganz \cite{Ganz2026monic}, who works over a field of characteristic zero
with $G$-torsors $U\to B$ over a variety for which the twisted quotients exist as varieties. For
finite $G$-sets $S$, $T$ of the same positive cardinality $n$ with $\Z[S]\cong\Z[T]$ such that
$r=\cls S-\cls T$ is primitive in the Burnside group and has mark $0$ at every proper subgroup, he
gives an explicit monic polynomial of degree $n-1$ that annihilates $\rho_U(r)$ at $\Lef$ for every
such torsor, where $\rho_U\colon\Burn G\to\Kv$ sends $\cls X$ to $\cls{U\times^GX}$
\cite[Proposition~4.3, p.~14]{Ganz2026monic}. Every monic polynomial in $\Lef$ becomes invertible
in his completion \cite[Section~2.2, p.~8]{Ganz2026monic}; he states vanishing in the completion
for products $b_p(U_p)\,b_q(U_q)$ at distinct primes of specific relations $b_p$ built from
$(\Z/p)^2$ \cite[Corollary~4.4, p.~16]{Ganz2026monic}, which an explicit monic polynomial of
degree $2p(p+1)q(q+1)-1$ annihilates \cite[Theorem~3.1, p.~10]{Ganz2026monic}. \Cref{thm:A}
assumes neither primitivity nor the vanishing of proper marks and holds over a field of any
characteristic; it gives one monic polynomial, by an existence proof, for all of $\IZ G$ at once,
and only for the torsor $\Spec D\to\Spec k$. Barez proves that two non-isomorphic sets of
cardinality $24$ for the dihedral group of order twelve have isomorphic integral permutation
modules \cite[Proposition~2.1, p.~3]{Barez2026}, and gives a monic annihilator of degree $11$ for
the classes they define over a field of characteristic zero, for geometrically connected covers
of smooth projective curves with this group whose geometric inertia groups have order two, under
a further condition he states at central inertia \cite[Section~3 and Proposition~3.1, p.~4, and
Sections~3.1--3.3, pp.~4--6]{Barez2026}.

Rökaeus computes the class of the torus of units of a finite separable algebra over any field
\cite[Theorems~4.20 and~5.2 of arXiv:0708.4396v3]{Rokaeus2011}, with an equivariant form by Bergh
\cite[Theorems~1--3 of arXiv:1409.5410v1]{Bergh}; the proof of \cref{thm:A} uses the corresponding
formula \cref{thm:torus} for $\Spec\TLW G\emptyset$. We construct the polynomial in $\Burn G[t]$ and
identify its evaluated image in $\Kv$.

\Cref{thm:A} gives, for one pair, $\Delta(\Lef)\,u=0$ for a monic $\Delta$, while
$\Lef$-equivalence of $\XS S$ and $\XS T$ is the case $\Delta=t^N$.

\subsection*{The idea of the proofs}

For a finite $G$-set $S$ with $N$ elements, \cref{sec:orbit} constructs an element $\oc G\emptyset$
of $\Burn G[t]$, written $c_S$, whose mark at every subgroup $K$ is $\prod_O(t^{\card O}-1)$, the
product over the $K$-orbits $O$ of $S$, and \cref{thm:torus} identifies $\reaL(c_S)$ with the class
of $\Spec\TLW G\emptyset$, the spectrum of the ring of $G$-invariant Laurent polynomials in the
$x_s$, $s\in S$, with coefficients in $D$ (\cref{sec:orbit-torus}); this class depends only on the $\Z[G]$-module $\Z[S]$. If
$\Z[S]\cong\Z[T]$, then $\reaL(c_T-c_S)=0$. The empty pair contributes zero. Suppose henceforth
that $N\geq1$. The coefficients of $c_T-c_S$ vanish in degrees $N$ and above, the coefficient of
$t^{N-1}$ is $\cls S-\cls T$, and the coefficients of lower degree are differences
$\aco mT-\aco mS$ built from the symmetric powers of $S$ and $T$ (\cref{lem:coefficients}); they
lie in $\IZ G$ because symmetric powers preserve integral equivalence
(\cref{prop:symmetric-powers,prop:coefficient-differences}). Hence $\Lef^{N-1}\rea(\cls S-\cls T)$
is a $\Z$-combination of elements $\Lef^j\rea(z)$ with $j<N-1$ and $z\in\IZ G$. Put
$P=\rea(\IZ G)$, a finitely generated $\Z$-module because $\Burn G$ is one. A finite collection of
these recurrences makes $\Z[\Lef]P$ finitely generated over $\Z$. Cayley--Hamilton gives a common
monic annihilator. Multiplying the resulting equation by the inverse of its leading power of
$\Lef$ and iterating gives the filtration assertion, since every $\XS S$ is zero-dimensional
(\cref{sec:monic-proof}).

\Cref{thm:B} is reduced to \cref{thm:A} by two memberships in $\IZ G$. For the product, a rational
isomorphism gives an integral intertwiner of $S$ and $T$ with nonzero determinant $a$, the local
isomorphisms give an integral intertwiner of $S'$ and $T'$ whose determinant is prime to $2a$, and a
block matrix built from a Bézout relation between the two determinants is an integral isomorphism
$\Z[S\times S'\sqcup T\times T']\cong\Z[S\times T'\sqcup T\times S']$ (\cref{prop:product}). For the
multiple, $\cls{S'}-\cls{T'}$ has mark $0$ at every cyclic subgroup, and signed sums of cosets of
cyclic subgroups give a rationally equivalent pair whose difference multiplies it to
$\card G(\cls{S'}-\cls{T'})$ (\cref{prop:group-order}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0081}{\texttt{B0081}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where the last sentence of \cref{thm:A}
contains the result \texttt{R0182} and parts (a) to (d) of \cref{thm:B} are the result
\texttt{R0183}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0034/lean}{\texttt{papers/P0034/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Classes, marks and realisation}\label{sec:defs}


\subsection{Conventions}\label{sec:defs-conventions}

Coefficient rings and coordinate algebras are commutative, and $\N$ contains $0$. The fields $k$,
$D$, the algebras, all sets with a group action and the abstract group $G$ of
\cref{cor:uniform-group} lie in one universe, from whose finite sets the Burnside ring is built. For a $\Gamma$-set $X$ and $K\le\Gamma$, $X^K$ is the set of points fixed
by $K$, and $\conj Kg=g^{-1}Kg$. For a $\Gamma$-set $S$ and finite $W\subseteq S$, $\Gamma$
acts on such subsets by translation, $W^c=S\setminus W$, $W$ is \emph{$K$-stable} if $gW\subseteq W$
for $g\in K$, and $\stabin LW=L\cap\Stab_\Gamma(W)$ for $L\le\Gamma$.

\subsection{Varieties and their classes}\label{sec:defs-varieties}

Let $k$ be a field. A \emph{variety} over $k$ is a scheme $X$ with a morphism $X\to\Spec k$ that
is locally of finite type, quasi-compact and separated, not necessarily reduced, irreducible or
nonempty. The isomorphism classes of varieties over $k$ form a monoid under $\times_k$, and $\Kv$
is its monoid ring over $\Z$ modulo the ideal generated by the elements $X-Z-U$ for which there
are a closed immersion $Z\to X$ and an open immersion $U\to X$ over $k$ with complementary images;
$\cls X\in\Kv$ is the class of $X$, and $\cls{\Spec A}$ that of $\Spec A$ for a $k$-algebra $A$ of
finite type. We put $\Lef=\cls{\Spec k[x]}$, let $\Mk=\Kv[\Lef^{-1}]$ be the localisation of $\Kv$
away from $\Lef$ and $\loc\colon\Kv\to\Mk$ the localisation map, and we also write $\Lef$ for the
unit $\loc(\Lef)$ of $\Mk$.

For $k$-algebras $A$, $B$ of finite type the following rules hold. Isomorphic algebras have equal
classes, as isomorphic varieties do. If $\phi\colon A\to B$ is a surjective $k$-algebra map with
kernel $(g)$ and $C$ is a localisation of $A$ away from $g$, of finite type over $k$ through $A$,
then $\Spec B\to\Spec A$ is a closed immersion with image $V(g)$ and open complement $\Spec C$, so
$\cls{\Spec A}=\cls{\Spec B}+\cls{\Spec C}$; in particular
$\cls{\Spec A}=\cls{\Spec A/(g)}+\cls{\Spec A_g}$ for $g\in A$, and, in $A/I$ for an ideal $I$ and
the image $\bar g$ of $g$, $\cls{\Spec A/I}=\cls{\Spec A/(I+(g))}+\cls{\Spec(A/I)_{\bar g}}$.
Moreover $\cls{\Spec k}=1$, and the zero ring has class $0$ by the relation for
$X=Z=U=\emptyset$. If $I\subseteq\nil(A)$ is an ideal, then $\Spec(A/I)\to\Spec A$ is a closed
immersion onto $\Spec A$ with empty complement, so $\cls{\Spec A/I}=\cls{\Spec A}$. Localising
$A\times B$ away from $(1,0)$ gives $\cls{\Spec(A\times B)}=\cls{\Spec A}+\cls{\Spec B}$; if
$a_i$, $b_j$ generate $A$, $B$, then $(1,0)$, $(a_i,0)$, $(0,b_j)$ generate $A\times B$, so a
finite product of algebras of finite type is of finite type, and by induction
$\cls{\Spec\prod_{j\in J}A_j}=\sum_{j\in J}\cls{\Spec A_j}$ for finite $J$. From
$\Spec A\times_k\Spec B\cong\Spec(A\otimes_kB)$ we get
$\cls{\Spec(A\otimes_kB)}=\cls{\Spec A}\,\cls{\Spec B}$, hence $\cls{\Spec A[x]}=\cls{\Spec A}\,\Lef$
and $\cls{\Spec A[x_1,\dots,x_n]}=\Lef^n\cls{\Spec A}$ for $n\in\N$. If $A$ is finite-dimensional
over $k$, it is Artinian and $\dim\Spec A\le0$.

\begin{definition}\label{def:filtration}
For a variety $X$, $\dim X$ is the Krull dimension of its underlying topological space, with
$\dim X=-\infty$ if $X$ is empty. For $d\in\Z$, $\Fil d\subseteq\Mk$ is the additive subgroup
generated by the elements $\loc(\cls X)\,\Lef^{-n}$ for which $X$ is a variety, $n\in\Z$, and there
is $e\in\N$ with $\dim X\le e\le n-d$; thus $\Fil e\subseteq\Fil d$ for $d\le e$. The \emph{completion}
$\Mhat$ is the subgroup of $\prod_{d\in\Z}\Mk/\Fil d$ of the families $(f_d)_d$ such that $f_e$ maps
to $f_d$ whenever $d\le e$, and the \emph{completion map} $\cmap\colon\Mk\to\Mhat$ is
$x\mapsto(x\bmod\Fil d)_{d\in\Z}$.
\end{definition}

Products are formed in $\Kv$ or $\Mk$ before $\cmap$ is applied. As the component of $\cmap(x)$ at $d$ is $x\bmod\Fil d$, $\cmap(x)=0$ if and
only if $x\in\Fil d$ for every $d\in\Z$.

\subsection{Permutation modules and equivariant maps}\label{sec:defs-equivariant}

Let $R$ be a ring, $\Gamma$ a group and $S$, $T$ $\Gamma$-sets. We write $R[S]\cong R[T]$, and say
that $R[S]$ and $R[T]$ are \emph{isomorphic permutation modules}, if there is an $R$-linear
isomorphism $E$ of the free $R$-modules $R[S]\to R[T]$ such that $E(ge_s)=gE(e_s)$ for all
$g\in\Gamma$ and $s\in S$, where $\Gamma$ permutes the bases $(e_s)_{s\in S}$ and
$(e_t)_{t\in T}$ through its actions on $S$ and $T$.

From now on $D$ is a field extension of $k$ and $G=\Aut_k(D)$; if $[D:k]<\infty$, then $G$ is
finite. \emph{Finite Galois} means finite-dimensional and Galois. For a $G$-set $S$, $\ES S$ is the
$k$-subalgebra of $D^S$ of the maps $f\colon S\to D$ with $f(gs)=g(f(s))$ for all $g\in G$ and
$s\in S$. If $S$ is finite and $[D:k]<\infty$, then $\ES S$ is finite-dimensional over $k$, and
$\XS S=\Spec\ES S$ is a variety over $k$.

\subsection{Galois descent}\label{sec:defs-descent}

If $S$ is a $G$-set and $s\in S$ is such that every $t\in S$ equals $gs$ for some $g\in G$, then
evaluation at $s$ is an isomorphism of $k$-algebras from $\ES S$ onto the field $D^{\Stab(s)}$ of
elements of $D$ fixed by the stabiliser of $s$: it lands there and is injective because
$f(gs)=g(f(s))$, and for $c\in D^{\Stab(s)}$ the map $gs\mapsto g(c)$ is well defined and is an
inverse image. In particular $\ES{G/H}\cong D^H$ as $k$-algebras for every $H\le G$.

More generally, let $S$ be a $G$-set. There are points $s_\omega$, one in every $G$-orbit $\omega$
of $S$, such that restriction to the orbits and evaluation at the points $s_\omega$ give an
isomorphism of $k$-algebras from $\ES S$ onto $\prod_\omega D^{\Stab(s_\omega)}$. If $D/k$ is finite Galois and $S$
is finite, $\ES S$ is therefore an étale $k$-algebra.

Let $V$ be a $D$-vector space, $\rho$ a homomorphism from $G$ to the additive endomorphisms of
$V$, $L\le G$, and $F$ a field with a ring map $F\to D$, acting on $V$ through $D$. We say that
$F$ is a \emph{fixed field} of $L$ if an element of $D$ lies in the image of $F$ exactly when it is
fixed by every $g\in L$, and $\dim_FD=\card L$ (both sides read as $0$ when infinite). If
$[D:k]<\infty$, then $D^L$ is a fixed field of $L$ for every $L\le G$; if $D/k$ is finite Galois,
$k$ is a fixed field of $G$. The action $\rho$ is \emph{semilinear} if $\rho(g)(cv)=g(c)\rho(g)(v)$,
and $V^L=\{v\in V : \rho(g)v=v\text{ for all }g\in L\}$; if $\rho$ is semilinear and $F$ is a fixed
field of $L$, then $V^L$ is an $F$-subspace of $V$.

Let $\rho$ be semilinear and $F$ a fixed field of $L$. Then a family in $V^L$ that is linearly
independent over $F$ is linearly independent over $D$: in a $D$-relation with the fewest nonzero
coefficients, one of them normalised to $1$, applying $\rho(g)$ for $g\in L$ and subtracting gives
a shorter relation, which is zero by minimality, so every coefficient is fixed by $L$ and lies in
$F$, and the relation is a nontrivial $F$-relation, a contradiction. Consequently, if
$W\subseteq V^L$ is an $F$-subspace, every $x\in V^L$ in $\spn_D(W)$ lies in $W$, and $W=V^L$ if
$\spn_D(W)=V$. If $[D:k]<\infty$ and $V'\subseteq V$ is a $D$-subspace with $\rho(g)V'\subseteq V'$
for $g\in L$, then every $v\in V'$ lies in $\spn_D(V'\cap V^L)$: for an $F$-basis $(e_j)_{j}$ of
$D$, which has $\card L$ elements, the matrix $(l(e_j))_{l\in L,j}$ is invertible by Dedekind's
independence of characters, so there are $n_j\in D$ with $\sum_jn_jl(e_j)=\delta_{l,1}$, and then
$w_j=\sum_{l\in L}\rho(l)(e_jv)$ lies in $V'\cap V^L$ and $\sum_jn_jw_j=v$. In particular
$\spn_D(V^L)=V$, and $\dim_FV^L=\dim_DV$ if moreover $\dim_DV<\infty$.

\subsection{The Burnside ring and the realisation}\label{sec:defs-burnside}

The \emph{mark} of a $\Gamma$-set $X$ at $K\le\Gamma$ is $\mks XK=\card{X^K}\in\Z$ (read as $0$
if $X^K$ is infinite). The \emph{Burnside ring} $\Burn\Gamma$ is the set of the functions
$\varphi_X-\varphi_Y\colon\Sub(\Gamma)\to\Z$ with $X$, $Y$ finite; it is a subring of
$\Z^{\Sub(\Gamma)}$, as marks add on disjoint unions and multiply on products. The \emph{class} of a
finite $\Gamma$-set $X$ is $\cls X=\varphi_X$, so $\cls{X\sqcup Y}=\cls X+\cls Y$,
$\cls{X\times Y}=\cls X\cls Y$, isomorphic sets have equal classes, and every element is
$\cls X-\cls Y$. The ring map $\mrk K\colon\Burn\Gamma\to\Z$ is $f\mapsto f(K)$; elements with equal
marks are equal. Finally $\IZ\Gamma$ is the set of the differences $\cls X-\cls Y$ with $X$, $Y$
finite and $\Z[X]\cong\Z[Y]$.

For every group $\Gamma$, finite $\Gamma$-sets $X$, $Y$ with equal marks are isomorphic. Indeed, if
$X=\emptyset$, then $\card Y=\mks Y{\{1\}}=\mks X{\{1\}}=0$. Otherwise choose $x\in X$ whose stabiliser $H$ is maximal among the stabilisers of points of
$X$; as $\mks YH=\mks XH>0$, some $y\in Y$ has $H\le\Stab(y)$, and as $\mks X{\Stab(y)}>0$, some
$x'\in X$ has $\Stab(y)\le\Stab(x')$, so maximality gives $\Stab(y)=H$. The orbits of $x$ and $y$
are then isomorphic, their complements have equal marks, and induction on $\card X$ applies.

\begin{lemma}\label{lem:ideal}
For every group $\Gamma$, $\IZ\Gamma$ is an ideal of $\Burn\Gamma$.
\end{lemma}

\begin{proof}
It contains $0=\cls\emptyset-\cls\emptyset$ and, by inverting or adding equivariant isomorphisms,
is closed under negation and sums. For $c=\cls A-\cls B$ and an equivariant isomorphism
$E\colon\Z[X]\to\Z[Y]$, $c\,(\cls X-\cls Y)=\cls{A\times X\sqcup B\times Y}-\cls{A\times Y\sqcup
B\times X}$, and $\mathrm{id}\otimes E$ and $\mathrm{id}\otimes E^{-1}$ give
$\Z[A\times X]\cong\Z[A\times Y]$ and $\Z[B\times Y]\cong\Z[B\times X]$ for the diagonal actions.
\end{proof}

For a group $\Gamma$ and finite $\Gamma$-sets $S$, $T$, $\cls S-\cls T\in\IZ\Gamma$ if and only if
$\Z[S\sqcup U]\cong\Z[T\sqcup U]$ for some finite $\Gamma$-set $U$. Indeed,
$\cls{S\sqcup U}-\cls{T\sqcup U}=\cls S-\cls T$; conversely, if $\cls S-\cls T=\cls X-\cls Y$ with
$\Z[X]\cong\Z[Y]$, then $S\sqcup Y$ and $T\sqcup X$ have equal marks, hence are isomorphic, and
$\Z[S\sqcup Y]\cong\Z[T\sqcup X]\cong\Z[T\sqcup Y]$.

Let $[D:k]<\infty$. An equivariant bijection $e\colon S\to T$ of finite $G$-sets gives
$\ES S\cong\ES T$, $f\mapsto f\circ e^{-1}$, and restriction gives
$\ES{S\sqcup T}\cong\ES S\times\ES T$; hence $\cls{\XS S}=\cls{\XS T}$ in the first case,
$\cls{\XS{S\sqcup T}}=\cls{\XS S}+\cls{\XS T}$, and $\cls{\XS S}=0$ if $S$ is empty. If
$S,T,S',T'$ are finite $G$-sets with $\cls S-\cls T=\cls{S'}-\cls{T'}$ in $\Burn G$, then
$S\sqcup T'$ and $S'\sqcup T$ have equal marks, hence are isomorphic, and so
$\cls{\XS S}-\cls{\XS T}=\cls{\XS{S'}}-\cls{\XS{T'}}$. Thus
$\rea(\cls S-\cls T)=\cls{\XS S}-\cls{\XS T}$ defines a map $\rea\colon\Burn G\to\Kv$, the
\emph{realisation}.
Now let $D/k$ be finite Galois. If $S$ is a point, the values of $f\in\ES S$ are fixed by $G$, so
$\ES S\cong k$ and $\cls{\XS S}=1$. On $D^S$, $(g\cdot f)(s)=g(f(g^{-1}s))$ is a semilinear action
with invariants $\ES S$, and $k$ is a fixed field of $G$; by Galois descent (\cref{sec:defs-descent})
$\ES S$ spans $D^S$ over $D$ and $\dim_k\ES S=\card S$. The $k$-algebra map
$\mu\colon\ES S\otimes_k\ES T\to\ES{S\times T}$, $\mu(f\otimes f')(s,t)=f(s)f'(t)$, has an image
whose $D$-span contains every point mass $\delta_{(s,t)}$, the function
$(s',t')\mapsto\delta_s(s')\delta_t(t')$ with $\delta_s\in\spn_D(\ES S)$ and
$\delta_t\in\spn_D(\ES T)$, and so equals $D^{S\times T}$; by descent the image is $\ES{S\times T}$, and as both sides have dimension
$\card S\card T$, $\mu$ is an isomorphism. Hence $\cls{\XS{S\times T}}=\cls{\XS S}\cls{\XS T}$, and
$\rea$ is a ring homomorphism with $\rea(\cls S)=\cls{\XS S}$ and
$\rea(\cls S-\cls T)=\cls{\XS S}-\cls{\XS T}$. We then write $\reaL\colon\Burn G[t]\to\Kv$ for the
ring homomorphism $\sum_ic_it^i\mapsto\sum_i\rea(c_i)\Lef^i$.

\section{Orbit polynomials and the torus formula}\label{sec:orbit}


Let $\Gamma$ be a group, $S$ a finite $\Gamma$-set and $K\le\Gamma$. For a single $K$-orbit $O$ we
write $t^{\card O}=(t^{\card O}-1)+1$; expanding the product of these factors over the orbits of
$S$ amounts to keeping or deleting the factor $t^{\card O}-1$ of each orbit. For finite $\Gamma$
this section turns the resulting identity into a recursion in $\Burn\Gamma[t]$ that expresses the
class attached to a set $W\subseteq S$ through the classes attached to strict supersets of $W$. It
yields a polynomial $\oc\Gamma\emptyset$ whose mark at every $K$ is $\prod_O(t^{\card O}-1)$
(\cref{prop:orbit-class}), whose realisation is the class of the invariants of a Laurent polynomial
ring (\cref{thm:torus}). The coefficients of $\oc\Gamma\emptyset$ are studied in \cref{sec:coeff};
\cref{thm:torus} is used in \cref{sec:monic} and proved directly after its statement.

For $K\le\Gamma$ and $U\subseteq S$ the $K$-orbits meeting $U$ are the sets $Ks$ with $s\in U$, and
\[
\op KU=\prod_{O\in\{Ks\,:\,s\in U\}}\bigl(t^{\card O}-1\bigr)\qquad\text{in }\Z[t].
\]
If $U$ is $K$-stable, these orbits are contained in $U$ and partition it, so
$\card U=\sum_O\card O$; moreover $\op K\emptyset=1$. For $N\in\N$, $\rfl N$ is the additive map
$\Z[t]\to\Z[t]$ with $t^i\mapsto t^{N-i}$ for $i\le N$ and $t^i\mapsto t^i$ for $i>N$. For
$c\in\Burn\Gamma[t]$, $\mrk K(c)\in\Z[t]$ is obtained by applying $\mrk K$ to every coefficient;
by \cref{sec:defs-burnside}, $c\in\Burn\Gamma[t]$ is determined by the polynomials $\mrk K(c)$,
$K\le\Gamma$.

\subsection{Orbit classes}\label{sec:orbit-classes}

For finite $\Gamma$, subgroups $L,K\le\Gamma$ and $W\subseteq S$ put
\[
\ocm LWK=\sum_{g\in\Gamma,\ \conj Kg\le L}\op{\conj Kg}{W^c}\in\Z[t].
\]
For every $A\subseteq S$ choose an element $r_L(A)$ of the $L$-orbit of $A$ under
translation, depending only on that orbit, and let
$\reps LW=\{r_L(A):W\subsetneq A\subseteq S\}$.

\begin{proposition}\label{prop:orbit-class}
Let $\Gamma$ be a group and $S$ a finite $\Gamma$-set.
\begin{enumerate}[label=(\alph*)]
\item If $m\in\N$ is nonzero and $c,c'\in\Burn\Gamma[t]$ satisfy
$m\,\mrk K(c)=m\,\mrk K(c')$ for every $K\le\Gamma$, then $c=c'$.
\end{enumerate}
If moreover $\Gamma$ is finite, then:
\begin{enumerate}[label=(\alph*),resume]
\item For every $L\le\Gamma$ and every $L$-stable $W\subseteq S$ there is exactly one
$\oc LW\in\Burn\Gamma[t]$ with
\[
\card L\cdot\mrk K(\oc LW)=\ocm LWK\qquad\text{for every }K\le\Gamma;
\]
if $W$ is not $L$-stable we put $\oc LW=0$.
\item For every $L\le\Gamma$ and every $L$-stable $W\subseteq S$,
\[
\oc LW=t^{\card{W^c}}\cls{\Gamma/L}-\sum_{r\in\reps LW}\oc{\stabin Lr}r.
\]
\item $\mrk K(\oc\Gamma\emptyset)=\op KS=\prod_{O}(t^{\card O}-1)$, the product over the
$K$-orbits $O$ of $S$, for every $K\le\Gamma$.
\end{enumerate}
For an arbitrary group $\Gamma$, $K,L\le\Gamma$ and $g\in\Gamma$:
\begin{enumerate}[label=(\alph*),resume]
\item $x\in\conj Kg$ if and only if $gxg^{-1}\in K$, and the coset $gL\in\Gamma/L$ is fixed by $K$
if and only if $\conj Kg\le L$, that is, if and only if $g^{-1}kg\in L$ for every $k\in K$. If
$\Gamma$ is finite, then $\card{\{g\in\Gamma:\conj Kg\le L\}}=\card L\cdot\mks{\Gamma/L}K$.
\end{enumerate}
\end{proposition}

Part (d) is the mark formula \cite[Lemma~4.2, p.~14]{Ganz2026monic} of Ganz's polynomial $Q^G_S$,
which is defined by a recursion \cite[(5), p.~13]{Ganz2026monic}, and Ganz identifies its image
under the map $\rho_U\colon\Burn G\to\Kv$, $\cls X\mapsto\cls{U\times^GX}$, attached to a right
$G$-torsor $U\to B$ over a variety \cite[Section~4.1, p.~12]{Ganz2026monic}, with the class of the
torus twisted by $U$ \cite[Proposition~4.1, p.~13]{Ganz2026monic}.

\begin{proof}
(e) The first assertion is the definition of $\conj Kg$. For $k\in K$, $kgL=gL$ holds if and only if
$g^{-1}kg\in L$. The map $g\mapsto gL$ sends $\{g:\conj Kg\le L\}$ onto $(\Gamma/L)^K$, and its
fibres are the cosets $gL$, each with $\card L$ elements.

(a) As $\Z[t]$ is a domain and $m\ne0$, every coefficient of $c-c'$ has all marks $0$ and vanishes.

For (b) to (d) we use three identities in $\Z[t]$. First, let $W$ be $K$-stable; then so is $W^c$,
and expanding $\prod_O\bigl((t^{\card O}-1)+1\bigr)$ over the $K$-orbits $O$ in $W^c$, a choice of
the factor $1$ on a set of orbits corresponds to the $K$-stable set $A\supseteq W$ obtained by adding
these orbits to $W$, and the remaining factors give $\op K{A^c}$. Hence
\[
t^{\card{W^c}}=\sum_{A\supseteq W,\ A\ K\text{-stable}}\op K{A^c}.
\]
Second, $\op{hKh^{-1}}{hU}=\op KU$ for $h\in\Gamma$, since $O\mapsto hO$ maps the $K$-orbits meeting
$U$ onto the $hKh^{-1}$-orbits meeting $hU$ and preserves sizes. Substituting $g\mapsto gl$ in the
definition of $\omega$ gives $\ocm{lHl^{-1}}{lW}K=\ocm HWK$ for $l\in\Gamma$ and $H\le\Gamma$; as
$\stabin L{lA}=l\,\stabin LA\,l^{-1}$ for $l\in L$, the function $A\mapsto\ocm{\stabin LA}AK$ is
constant on $L$-orbits of subsets. Third, if $W$ is $L$-stable, $L$ permutes the strict supersets
of $W$, the fibres of $A\mapsto r_L(A)$ on them are the $L$-orbits $Lr$, and
$\card{Lr}\cdot\card{\stabin Lr}=\card L$; by the second identity, therefore,
\[
\sum_{A\supsetneq W}\ocm{\stabin LA}AK=\sum_{r\in\reps LW}\card{Lr}\,\ocm{\stabin Lr}rK.
\]

Now let $W$ be $L$-stable, $n=\card{W^c}$, and let $c_r\in\Burn\Gamma[t]$ satisfy
$\card{\stabin Lr}\,\mrk K(c_r)=\ocm{\stabin Lr}rK$ for every $r\in\reps LW$ and every $K$. We show
that $c=t^n\cls{\Gamma/L}-\sum_rc_r$ satisfies $\card L\,\mrk K(c)=\ocm LWK$ for every $K$. Fix $K$
and let $\Gamma_K=\{g\in\Gamma:\conj Kg\le L\}$. By (e), $\card L\,\mrk K(t^n\cls{\Gamma/L})
=\sum_{g\in\Gamma_K}t^n$. By the third identity, and exchanging the sums, since
$\conj Kg\le\stabin LA$ holds exactly when $g\in\Gamma_K$ and $A$ is $\conj Kg$-stable,
\[
\card L\sum_r\mrk K(c_r)=\sum_r\card{Lr}\,\card{\stabin Lr}\,\mrk K(c_r)
=\sum_{A\supsetneq W}\ocm{\stabin LA}AK
=\sum_{g\in\Gamma_K}\ \sum_{A\supsetneq W,\ A\ \conj Kg\text{-stable}}\op{\conj Kg}{A^c}.
\]
For $g\in\Gamma_K$, $W$ is $\conj Kg$-stable, so by the first identity, applied to $\conj Kg$,
the first sum minus the second is $\sum_{g\in\Gamma_K}\op{\conj Kg}{W^c}=\ocm LWK$.

(b) Every $r\in\reps LW$ is $\stabin Lr$-stable with $\card{r^c}<\card{W^c}$, so existence follows
from the last paragraph by strong induction on $\card{W^c}$; uniqueness is (a) with
$m=\card L\ne0$. (c) By the last paragraph with $c_r=\oc{\stabin Lr}r$, the right-hand side
satisfies the equation of (b), so (a) gives (c). (d) Here $\Gamma_K=\Gamma$ and $g^{-1}S=S$, so by
the conjugation identity $\ocm\Gamma\emptyset K=\sum_{g\in\Gamma}\op{\conj Kg}S=\card\Gamma\,\op KS$,
and $\card\Gamma$ cancels in $\Z[t]$.
\end{proof}

\subsection{Laurent invariants and the torus formula}\label{sec:orbit-torus}

Let $k$, $D$ and $G=\Aut_k(D)$ be as in \cref{sec:defs-equivariant} and $S$ a $G$-set. Let
$\Lambda_S=\Z^{(S)}$ be the group of finitely supported functions $S\to\Z$, $\Laur S$ its group
algebra over $D$ with basis $(x^\ell)_{\ell\in\Lambda_S}$, $x_s=x^{e_s}$ and $x_s^{-1}=x^{-e_s}$. For
$g\in G$ put $(g\ell)(s)=\ell(g^{-1}s)$ and $g(\sum_\ell c_\ell x^\ell)=\sum_\ell g(c_\ell)x^{g\ell}$.
This is a ring endomorphism of $\Laur S$ with $g(h(f))=(gh)(f)$, $1(f)=f$, $g(cf)=g(c)\,g(f)$ for
$c\in D$, and $g(x_s^{\pm1})=x_{gs}^{\pm1}$. The $D$-algebra map
$P=D[X_s:s\in S]\to\Laur S$, $X_s\mapsto x_s$, is injective. Let $S$ be finite. For $W\subseteq S$,
$\LaurW W$ is the $D$-subalgebra of $\Laur S$ generated by the $x_s$ and $x_s^{-1}$ with $s\notin W$,
and $g$ maps it into $\LaurW{gW}$. For $L\le G$,
\[
\TLW LW=\{f\in\LaurW W: g(f)=f\text{ for every }g\in L\}
\]
is a $k$-subalgebra. If $[D:k]<\infty$ and $W$ is $L$-stable, $\TLW LW$ is of finite type over
$k$ (\cref{thm:torus} and its proof), and we put $\tc LW=\cls{\Spec\TLW LW}\in\Kv$; if $W$ is not
$L$-stable, $\tc LW=0$.

\needspace{8\baselineskip}
With $\Gamma=G$, the classes $\oc LW$ of \cref{prop:orbit-class} and the classes $\tc LW$ satisfy
the same recursion:

\begin{theorem}\label{thm:torus}
Let $D/k$ be finite Galois and $S$ a finite $G$-set.
\begin{enumerate}[label=(\alph*)]
\item For every $L\le G$ and every $L$-stable $W\subseteq S$, $\reaL(\oc LW)=\tc LW$.
\item $\reaL(\oc G\emptyset)=\cls{\Spec\TLW G\emptyset}$.
\item If $T$ is a finite $G$-set with $\Z[S]\cong\Z[T]$, then $\reaL(\oc G\emptyset)$ formed with
$S$ equals $\reaL(\oc G\emptyset)$ formed with $T$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \cref{thm:torus}]
Let $L\le G$, let $W\subseteq S$ be $L$-stable, $n=\card{W^c}$ and $F=D^L$, a fixed field of $L$. Let
$G$ act on $P=D[X_s : s\in S]$ by $g(\sum_\alpha c_\alpha X^\alpha)=\sum_\alpha g(c_\alpha)X^{g_*\alpha}$,
that is, on the coefficients and by $X_s\mapsto X_{gs}$; this action is semilinear. Let
$B=\BLW LW$ be the $k$-algebra of the $L$-invariant polynomials in the $X_s$, $s\notin W$. We
compute $\cls{\Spec B}$ in two ways.

\emph{Affine space.} The $D$-span of the $X_s$, $s\notin W$, is $L$-stable of dimension $n$, so by
Galois descent (\cref{sec:defs-descent}) it has a $D$-basis $b_1,\dots,b_n$ of $L$-invariant
elements. The $F$-algebra map $\phi\colon F[y_1,\dots,y_n]\to B$, $y_i\mapsto b_i$, becomes after
extension of scalars the isomorphism $D[y_1,\dots,y_n]\to D[X_s : s\notin W]$, so it is injective;
its image is an $F$-subspace of invariants whose $D$-span contains $B$, so it is onto by Galois
descent. Thus the spectrum of $B$ is an affine $n$-space over $F$, regarded as a $k$-scheme, $B$
is of finite type, and $\cls{\Spec B}=\Lef^n\cls{\Spec F}$, since a polynomial ring multiplies
the class by $\Lef$ (\cref{sec:defs-varieties}). By evaluation on a transitive set
(\cref{sec:defs-descent}), $\ES{G/L}\cong F$; as $\rea$ is a ring map with
$\rea(\cls X)=\cls{\XS X}$ (\cref{sec:defs-burnside}), $\cls{\Spec B}=\reaL(t^n\cls{G/L})$.

\emph{Layers.} For $U\subseteq S$ let $\esym mU$ be the $m$-th elementary symmetric polynomial in the
$X_s$, $s\in U$; then $\esym m{W^c}\in B$. Let $I_j\subseteq B$ be the ideal generated by the
$\esym m{W^c}$ with $n<m+j$, and for $j\le n$ let $\bar e$ be the image of $e=\esym{n-j}{W^c}$ in
$B/I_j$ and $\layer j=(B/I_j)[\bar e^{-1}]$. Then $I_0=0$, as $\esym m{W^c}=0$ for $m>n$,
$I_{j+1}=I_j+(e)$ for $j\le n$, and $I_{n+1}=B$, as $\esym0{W^c}=1$. The scissors relation for the closed subscheme of $\Spec B/I_j$
cut out by $\bar e$ and its open complement (\cref{sec:defs-varieties}) gives
$\cls{\Spec B/I_j}=\cls{\Spec B/I_{j+1}}+\cls{\Spec\layer j}$, so
$\cls{\Spec B}=\sum_{j=0}^{n}\cls{\Spec\layer j}$.

\emph{The layer map.} For $Z\subseteq S$ let $\tres Z\colon P\to\Laur S$ be the $D$-algebra map with
$X_s\mapsto0$ for $s\in Z$ and $X_s\mapsto x_s$ for $s\notin Z$; then
$\tres{gZ}(g(p))=g(\tres Z(p))$. Let $\strata Wj$ be the set of $W'\supseteq W$ with
$\card{W'}=\card W+j$, which $L$ permutes, and $\Sig j$ the $k$-algebra of the families
$(\Phi(W'))_{W'\in\strata Wj}$ with $\Phi(W')\in\LaurW{W'}$ and $g(\Phi(W'))=\Phi(gW')$ for
$g\in L$. As $\tres{W'}(\esym m{W^c})$ is the image of $\esym m{W'^c}$, it vanishes for $n<m+j$, and
$\tres{W'}(e)=\prod_{s\notin W'}x_s$ is a unit; so $b\mapsto(\tres{W'}(b))_{W'}$ induces a $k$-algebra
map $\lambda_j\colon\layer j\to\Sig j$.

Its kernel is nil. Let $I^P\subseteq P$ be the ideal generated by the $\esym m{W^c}$ with $n<m+j$
and the $X_s$ with $s\in W$, and let $p\in P$ with $\tres{W'}(p)=0$ for every $W'\in\strata Wj$. If
no product $e^Np^m$ lay in $I^P$, there would be a prime ideal $\mathfrak q\supseteq I^P$ containing neither
$e$ nor $p$. Let $Z$ be the set of $s\in W^c$ with $X_s\in\mathfrak q$ and $d=\card{W^c\setminus Z}$. If
$\card Z<j$, then $\esym d{W^c}\in\mathfrak q$, and as $\esym d{W^c}-\prod_{s\in W^c\setminus Z}X_s$ lies
in $(X_s : s\in Z)$, some $X_s$ with $s\in W^c\setminus Z$ would lie in $\mathfrak q$; if $\card Z>j$, then
$e$ lies in $(X_s : s\in Z)\subseteq\mathfrak q$; if $\card Z=j$, then $W\cup Z\in\strata Wj$ and
$p\in(X_s : s\in W\cup Z)\subseteq\mathfrak q$. Each case contradicts the choice of $Z$ or of $\mathfrak q$. Next, $B\cap I^P\subseteq I_j$: applying the map that sets
$X_s=0$ for $s\in W$ to an expression of $x\in B\cap I^P$ in the generators writes $x$ with
coefficients in $D[X_s : s\notin W]$, which is the $D$-span of $B$ by Galois descent, so $x$ lies
in the $D$-span of $I_j$ and, being invariant, in $I_j$ by Galois descent. Hence if
$\lambda_j(\bar b\,\bar e^{-a})=0$, then $\lambda_j(\bar b)=0$, $e^Nb^m\in B\cap I^P\subseteq I_j$
for some $N$, $m$, and $(\bar b\,\bar e^{-a})^m=0$ in $\layer j$.

It is onto. Let $\Phi\in\Sig j$ and, for $W'\in\strata Wj$, $U_{W'}=\prod_{s\notin W'}X_s$, so that
$\tres{W'}(U_{W'})=\tres{W'}(e)$ and $\tres{W''}(U_{W'})=0$ for $W''\ne W'$ in $\strata Wj$. Clearing
the denominators $x_s^{-1}$, $s\notin W'$, gives $v_{W'}\in D[X_s : s\notin W]$ and $N_{W'}\in\N$
with $\Phi(W')\,\tres{W'}(e)^{N_{W'}}=\tres{W'}(v_{W'})$. With $M=\max_{W'}(N_{W'}+1)$ the
polynomial $p=\sum_{W'}U_{W'}\,v_{W'}\,e^{M-N_{W'}-1}\in D[X_s : s\notin W]$ satisfies
$\tres{W'}(p)=\Phi(W')\,\tres{W'}(e)^M$ for every $W'\in\strata Wj$. Let $\mathcal V$ be the
$D$-space of functions from the finite subsets of $S$ to $\Laur S$, with the semilinear action
$(g\Psi)(A)=g(\Psi(g^{-1}A))$. Extend families on $\strata Wj$ by zero on this ambient $D$-space;
the extension is $D$-linear and injective, its restriction to $\Sig j$ takes values in
$\mathcal V^L$, as $L$ permutes $\strata Wj$, and the extensions of the elements of the image of
$\lambda_j$ form an $F$-subspace $\mathcal Q\subseteq\mathcal V^L$, as
$c\,\lambda_j(y)=\lambda_j(\bar c\,y)$ for $c\in F\subseteq B$. The $D$-linear map
$\gamma\colon P\to\mathcal V$ sending $q$ to $A\mapsto\tres A(q)\,\tres A(e)^{-M}$ on $\strata Wj$
and to $0$ elsewhere sends $p$ to the extension of $\Phi$ and $b\in B$ to that of
$\lambda_j(\bar b\,\bar e^{-M})$. As $p$ lies in the $D$-span of $B$, the extension of $\Phi$ lies in
the $D$-span of $\mathcal Q$, and being invariant it lies in $\mathcal Q$ by Galois descent.

\emph{Grouping by stabilisers.} Let $\sreps LWj=r_L(\strata Wj)$, with $r_L$ as in \cref{sec:orbit}.
For $r$ in it, $r$ is $\stabin Lr$-stable, and $\Phi\mapsto(\Phi(r))_r$ is an isomorphism of
$k$-algebras $\Sig j\to\prod_{r\in\sreps LWj}\TLW{\stabin Lr}{r}$, with inverse
$(c_r)_r\mapsto(W'\mapsto l^{-1}(c_{r_L(W')}))$ for any $l\in L$ with $lW'=r_L(W')$; this does not
depend on $l$, as two choices differ by an element of $\stabin L{r_L(W')}$, and for the same reason
the family it defines lies in $\Sig j$. Since $B$ is of finite
type, so are $\layer j$, its image $\Sig j$ and the factors $\TLW{\stabin Lr}{r}$. A quotient by a
nil ideal and a finite product of algebras have the classes of the algebra and the sum of the
classes (\cref{sec:defs-varieties}), so
$\cls{\Spec\layer j}=\cls{\Spec\Sig j}=\sum_{r\in\sreps LWj}\tc{\stabin Lr}{r}$. For $j=0$,
$\strata W0=\{W\}$ and the term is $\tc LW$; for $j\ge1$ the sets $\sreps LWj$ are disjoint, as their
members have different sizes, and their union is $\reps LW$. Hence
\[
\reaL\bigl(t^n\cls{G/L}\bigr)=\cls{\Spec B}=\tc LW+\sum_{r\in\reps LW}\tc{\stabin Lr}{r}.
\tag{$\dagger$}
\]

(a) We argue by strong induction on $n$, for all $L\le G$ and all $L$-stable $W$ at once. Every
$r\in\reps LW$ satisfies $\card{r^c}<n$ and is $\stabin Lr$-stable, so
$\reaL(\oc{\stabin Lr}r)=\tc{\stabin Lr}r$ by induction. Applying the ring map $\reaL$ to
\cref{prop:orbit-class}(c) and using ($\dagger$),
\[
\reaL(\oc LW)=\reaL\bigl(t^n\cls{G/L}\bigr)-\sum_{r\in\reps LW}\tc{\stabin Lr}r=\tc LW.
\]

(b) The empty set is $G$-stable, so (a) applies and $\tc G\emptyset=\cls{\Spec\TLW G\emptyset}$.

(c) Let $E\colon\Z[S]\to\Z[T]$ be an equivariant isomorphism. On coefficients it is an isomorphism
$\epsilon\colon\Lambda_S\to\Lambda_T$ with $\epsilon(g\ell)=g\,\epsilon(\ell)$, so
$cx^\ell\mapsto cx^{\epsilon(\ell)}$ is a $D$-algebra isomorphism $\Laur S\to\Laur T$ that commutes
with every $g\in G$, with inverse induced by $\epsilon^{-1}$. Every monomial $x^\ell$ is a product
of powers of the $x_s^{\pm1}$, so $\LaurW\emptyset=\Laur S$, and likewise for $T$; hence the
isomorphism restricts to an isomorphism of $k$-algebras between the two rings $\TLW G\emptyset$.
Isomorphic algebras have equal classes (\cref{sec:defs-varieties}), and (b) for $S$ and for $T$
gives (c).
\end{proof}

If only $[D:k]<\infty$ is assumed, the steps \emph{Affine space} to \emph{Grouping by stabilisers}
still apply, as they use only that $D^L$ is a fixed field of $L$, and give for every $L\le G$ and
every $L$-stable $W\subseteq S$
\[
\Lef^{\card{W^c}}\cls{\Spec D^L}=\cls{\Spec\BLW LW}=\tc LW+\sum_{r\in\reps LW}\tc{\stabin Lr}{r}.
\]

\section{Symmetric powers and integral differences}\label{sec:coeff}


This section expresses the reflected coefficients $\aco iS$ of the orbit class
$c_S=\oc{\Gamma}{\emptyset}$ of \cref{prop:orbit-class} through the classes of the symmetric
powers of $S$, and shows that $\aco mS-\aco mT\in\IZ\Gamma$ when $\Z[S]\cong\Z[T]$
(\cref{prop:coefficient-differences}). The isomorphism $\Z[S]\cong\Z[T]$ is used without identifying
$S$ with $T$: as a linear change of variables it identifies the permutation modules on the
monomials of each degree (\cref{prop:symmetric-powers}).

For a $\Gamma$-set $S$ and $m\in\N$ let $\Mon mS$ be the set of finitely supported functions
$d\colon S\to\N$ with $\sum_{s}d(s)=m$, with the action $(gd)(s)=d(g^{-1}s)$; it is finite if
$S$ is. For $s\in S$ let $\delta_s\in\Mon1S$ be the function with value $1$ at $s$ and $0$ elsewhere.

\begin{proposition}\label{prop:symmetric-powers}
Let $R$ be a ring, $\Gamma$ a group and $S$, $T$ $\Gamma$-sets.
\begin{enumerate}[label=(\alph*)]
\item If $R[S]\cong R[T]$, then $R[\Mon mS]\cong R[\Mon mT]$ for every $m\in\N$.
\item The map $s\mapsto\delta_s$ is a bijection $S\to\Mon1S$ with $\delta_{gs}=g\delta_s$ for all
$g\in\Gamma$ and $s\in S$.
\end{enumerate}
\end{proposition}

\begin{proof}
(b) If $d\in\Mon1S$, then $d(s)=1$ for some $s$ and $d$ vanishes elsewhere, as the values sum to
$1$; hence $d=\delta_s$. The map is injective, and $(g\delta_s)(t)=\delta_s(g^{-1}t)=\delta_{gs}(t)$.

(a) We use the functoriality of the symmetric algebra and its monomial basis. Let
$E\colon R[S]\to R[T]$ be an isomorphism of $R[\Gamma]$-modules (\cref{sec:defs-equivariant}),
$P_S=R[x_s:s\in S]$, and $\ell_S\colon R[S]\to P_S$ the linear map $e_s\mapsto x_s$. For a linear
map $F\colon R[S]\to R[T]$ let $\Phi_F\colon P_S\to P_T$ be the substitution, the $R$-algebra map
with $\Phi_F(x_s)=\ell_T(F(e_s))$. Comparing on the variables gives
$\Phi_{F'}\circ\Phi_F=\Phi_{F'\circ F}$ and $\Phi_{\mathrm{id}}=\mathrm{id}$, so $\Phi_E$ is an
isomorphism with inverse $\Phi_{E^{-1}}$. Both send variables to linear forms and hence
homogeneous polynomials of degree $m$ to homogeneous polynomials of degree $m$, so $\Phi_E$ maps
the submodule $H_m(S)$ of these onto $H_m(T)$. For $g\in\Gamma$ let $r_g$ be the renaming
$x_s\mapsto x_{gs}$; the algebra maps $\Phi_E\circ r_g$ and $r_g\circ\Phi_E$ agree on every $x_s$,
since $E(ge_s)=gE(e_s)$, so they are equal. Finally the monomials form a basis: the linear map
$\mu_S\colon R[\Mon mS]\to P_S$, $e_d\mapsto\prod_sx_s^{d(s)}$, is injective with image $H_m(S)$,
and $\mu_S(gv)=r_g\mu_S(v)$. Hence $\mu_T^{-1}\circ\Phi_E\circ\mu_S$ is an isomorphism
$R[\Mon mS]\to R[\Mon mT]$ of $R[\Gamma]$-modules.
\end{proof}

We apply $\rfl N$ of \cref{sec:orbit} to polynomials $f$ over any ring by the same rule,
$[t^i]\rfl N(f)=[t^{N-i}]f$ for $i\le N$ and $[t^i]\rfl N(f)=[t^i]f$ for $i>N$.

\begin{lemma}\label{lem:coefficients}
Let $\Gamma$ be a group, $S$ a finite $\Gamma$-set, $N=\card S$, and
$\sig mS=\cls{\Mon mS}\in\Burn\Gamma$ for $m\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\sig0S=1$ and $\sig1S=\cls S$.
\item Let $\Gamma$ be finite, $c_S=\oc{\Gamma}{\emptyset}\in\Burn\Gamma[t]$ the orbit class formed
with $S$, and $\aco iS=[t^i]\rfl N(c_S)\in\Burn\Gamma$ for $i\in\N$. Then
$\mrk K(\aco iS)=[t^i]\rfl N(\op KS)$ for every $K\le\Gamma$ and $i\in\N$, and
$\rfl N(c_S)\cdot\sum_{m\in\N}\sig mS\,t^m=1$ in $\Burn\Gamma[[t]]$, that is,
\[
\sum_{i=0}^{m}\aco iS\,\sig{m-i}S=\begin{cases}1,&m=0,\\0,&m\ne0,\end{cases}
\qquad m\in\N.
\]
Hence $\aco0S=1$, $\aco1S=-\cls S$, and for $m\ne0$
\[
\aco mS=-\sum_{i=0}^{m-1}\aco iS\,\sig{m-i}S.
\]
Moreover $[t^j]c_S=\aco{N-j}S$ for $j\le N$ and $[t^j]c_S=0$ for $j>N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Only the zero function has sum $0$, so $\Mon0S$ is a point and $\sig0S=1$; $\sig1S=\cls S$ by
\cref{prop:symmetric-powers}(b).

(b) Each coefficient of $\rfl N(f)$ is a coefficient of $f$, so $\mrk K$ applied coefficientwise
commutes with $\rfl N$, and \cref{prop:orbit-class}(d) gives $\mrk K(\aco iS)=[t^i]\rfl N(\op KS)$.
Since $\mrk K$ is a ring map and elements of $\Burn\Gamma$ with equal marks are equal, the identity
in $\Burn\Gamma[[t]]$ follows once we show, for every $K\le\Gamma$,
\begin{equation}\tag{$\ast$}
\rfl N\bigl(\op KS\bigr)\cdot\sum_{m\in\N}\mks{\Mon mS}K\,t^m=1\qquad\text{in }\Z[[t]].
\end{equation}
We count invariant multisets. A function $d\in\Mon mS$ is fixed by $K$ exactly when it is constant
on the $K$-orbits. For a $K$-stable $U\subseteq S$ let $\mathrm{Inv}(U,m)$ be the set of
$f\colon S\to\N$ that are constant on $K$-orbits, vanish off $U$ and have $\sum_tf(t)=m$, and
$P_U=\sum_m\card{\mathrm{Inv}(U,m)}\,t^m$; thus $\mks{\Mon mS}K=\card{\mathrm{Inv}(S,m)}$, and
$P_\emptyset=1$. Let $s\in U$ and $O=Ks$; then $O\subseteq U$ and $U\setminus O$ is $K$-stable. The
$f\in\mathrm{Inv}(U,m)$ with $f(s)=0$ form $\mathrm{Inv}(U\setminus O,m)$, and subtracting the
indicator function of $O$ is a bijection from those with $f(s)\ge1$ onto
$\mathrm{Inv}(U,m-\card O)$ if $\card O\le m$, while there are none if $\card O>m$. Hence
$(1-t^{\card O})P_U=P_{U\setminus O}$. On the other side the $K$-orbits in $U$ are $O$ and those in
$U\setminus O$, so $\op KU=(t^{\card O}-1)\op K{U\setminus O}$. By induction over $K$-stable sets,
removing one orbit at a time from $\op K\emptyset=1$, we get $\deg\op KU\le\card U$ and, as
$\rfl{a+b}(fg)=\rfl a(f)\rfl b(g)$ for $\deg f\le a$, $\deg g\le b$ and $\rfl a(t^a-1)=1-t^a$,
$\rfl{\card U}(\op KU)=(1-t^{\card O})\,\rfl{\card{U\setminus O}}(\op K{U\setminus O})$. The same
induction gives $\rfl{\card U}(\op KU)\,P_U=1$, and $U=S$ gives ($\ast$).

For $m=0$ the identity reads $\aco0S\,\sig0S=1$, so $\aco0S=1$ by (a). For $m\ne0$ the term $i=m$
is $\aco mS$, which gives the recursion, and $m=1$ gives $\aco1S=-\sig1S=-\cls S$. For $j\le N$,
$\aco{N-j}S=[t^{N-(N-j)}]c_S=[t^j]c_S$. For $j>N$, $\mrk K([t^j]c_S)=[t^j]\op KS=0$ for every $K$,
as $\deg\op KS\le N$; hence $[t^j]c_S=0$.
\end{proof}

\begin{proposition}\label{prop:coefficient-differences}
Let $\Gamma$ be a finite group and $S$, $T$ finite $\Gamma$-sets with $\Z[S]\cong\Z[T]$. Then
$\aco mS-\aco mT\in\IZ\Gamma$ for every $m\in\N$.
\end{proposition}

\begin{proof}
By strong induction on $m$. For $m=0$ the difference is $1-1=0$ by \cref{lem:coefficients}. For
$m\ne0$ the recursion of \cref{lem:coefficients} gives
$\aco mS-\aco mT=\sum_{i=0}^{m-1}\bigl(\aco iT\,\sig{m-i}T-\aco iS\,\sig{m-i}S\bigr)$, and each term
equals
\[
-\Bigl(\bigl(\aco iS-\aco iT\bigr)\sig{m-i}S+\aco iT\bigl(\cls{\Mon{m-i}S}-\cls{\Mon{m-i}T}\bigr)\Bigr).
\]
The first summand lies in $\IZ\Gamma$ because $\aco iS-\aco iT$ does, by the induction hypothesis
for $i<m$, and $\IZ\Gamma$ is an ideal (\cref{lem:ideal}). In the second, the sets $\Mon{m-i}S$ and
$\Mon{m-i}T$ are finite and $\Z[\Mon{m-i}S]\cong\Z[\Mon{m-i}T]$ by
\cref{prop:symmetric-powers}(a) with $R=\Z$, so the difference of their classes lies in
$\IZ\Gamma$ by definition, and so does its multiple by $\aco iT$. Hence every term, and the sum,
lies in $\IZ\Gamma$.
\end{proof}

\section{Proof of Theorem A}\label{sec:monic}


This section proves \cref{thm:A}. Let $P=\rea(\IZ G)$. For one pair $S$, $T$ with
$\Z[S]\cong\Z[T]$ and $N=\card S\ge1$, \cref{thm:torus} and \cref{lem:coefficients} give the
recurrence
\[
\Lef^{N-1}\rea(\cls S-\cls T)=\sum_{j<N-1}\rea\bigl(\aco{N-j}S-\aco{N-j}T\bigr)\Lef^j,
\]
whose coefficients lie in $P$ by \cref{prop:coefficient-differences}; the empty pair contributes
zero. A finite collection of these recurrences makes $\Z[\Lef]P$ finitely generated over $\Z$, and
the Cayley--Hamilton theorem gives a common monic annihilator. Multiplying the resulting equation by
the inverse of its leading power of $\Lef$ and iterating gives the filtration assertion. The proof
of \cref{thm:B} in \cref{sec:cyclic-proof} rests on \cref{thm:A}.
\label{sec:monic-proof}

\begin{proof}[Proof of \cref{thm:A}]
Let $D/k$ be finite Galois, $G=\Aut_k(D)$ and $P=\rea(\IZ G)\subseteq\Kv$.

\emph{Step 1: finite generation.} The set $\Sub(G)$ is finite, as a subgroup is determined by its
underlying subset. Hence $\Z^{\Sub(G)}$ is a finitely generated free $\Z$-module, its submodule
$\Burn G$ is Noetherian, and the ideal $\IZ G$ (\cref{lem:ideal}) and its image $P$ are finitely
generated $\Z$-modules.

\emph{Step 2: the recurrence for one pair.} Let $S$, $T$ be finite $G$-sets with $\Z[S]\cong\Z[T]$
and $N=\card S$. An isomorphism of free modules preserves the rank, so $\card T=N$. The empty pair
contributes zero: if $N=0$, then $\cls S-\cls T=0$. Suppose henceforth that $N\ge1$; we show
\[
\Lef^{N-1}\,\rea(\cls S-\cls T)\in\spn_\Z\{\Lef^jw : w\in P,\ 0\le j<N-1\}.
\]
Let $c_S,c_T\in\Burn G[t]$ be the orbit classes $\oc G\emptyset$ of $S$ and of $T$. As
$\mrk K(c_S)=\op KS$ has degree at most $N$ for every $K\le G$ (\cref{prop:orbit-class}(d)), the
coefficients of $c_S$ above degree $N$ vanish (\cref{lem:coefficients}), so
$\reaL(c_S)=\sum_{i=0}^{N}\rea([t^i]c_S)\Lef^i$, which is $\cls{\Spec\TLW G\emptyset}$ by
\cref{thm:torus}(b); the same holds for $T$, and the two classes are equal by \cref{thm:torus}(c).
Put $p=c_T-c_S$, so that $\reaL(p)=0$. By \cref{lem:coefficients}, the coefficient $p_j$ of $t^j$
in $p$ is $\aco{N-j}T-\aco{N-j}S$ for $j\le N$ and $0$ for $j>N$; at $j=N$ it is $1-1=0$, so
$\deg p<N$, and at $j=N-1$ it is $\aco1T-\aco1S=\cls S-\cls T$. Splitting off the term $j=N-1$ of
$\reaL(p)=\sum_{j<N}\rea(p_j)\Lef^j=0$ gives
\[
\Lef^{N-1}\,\rea(\cls S-\cls T)=-\sum_{j<N-1}\rea(p_j)\,\Lef^j .
\]
For $j<N-1$, $p_j$ lies in $\IZ G$ by \cref{prop:coefficient-differences} applied to the inverse
isomorphism $\Z[T]\cong\Z[S]$, so $\rea(p_j)\in P$, which proves the claim.

\emph{Step 3: a common monic annihilator.} Every $v\in P$ is $\rea(\cls X-\cls Y)$ for finite
$G$-sets $X$, $Y$ with $\Z[X]\cong\Z[Y]$, as $\IZ G$ consists of such differences. By Step~2 there
is $n_v\in\N$ (namely $\card X-1$, or $0$ if $X$ is empty) with
$\Lef^{n_v}v\in\spn_\Z\{\Lef^jw : w\in P,\ j<n_v\}$. Choose a finite set $s$ generating $P$
(Step~1), put $r=1+\sum_{v\in s}n_v$, so that $n_v<r$ for $v\in s$, and let
$M=\spn_\Z\{\Lef^jw : w\in P,\ 0\le j<r\}$. If an element $c\in\Kv$ maps a set $Q$ into a
submodule, it maps $\spn_\Z Q$ into it. Hence, first, $\Lef^rw\in M$ for $w\in P$: it suffices to
take $w=v\in s$, and $\Lef^rv=\Lef^{r-n_v}(\Lef^{n_v}v)$ is a combination of elements
$\Lef^{j+r-n_v}w'$ with $w'\in P$ and $j+r-n_v<r$. Second, $\Lef M\subseteq M$, since
$\Lef\cdot\Lef^jw$ is a generator of $M$ for $j+1<r$ and lies in $M$ by the first point for
$j+1=r$. Third, $M$ is generated by the finitely many $\Lef^jv$ with $v\in s$ and $j<r$. So
multiplication by $\Lef$ is an endomorphism $\lambda$ of the finitely generated $\Z$-module $M$.
Choose a surjection $\pi\colon\Z^b\to M$ and a matrix $\Lambda$ with $\pi\Lambda=\lambda\pi$; its
characteristic polynomial $\Delta\in\Z[t]$ is monic, $\Delta(\Lambda)=0$ by the Cayley--Hamilton
theorem, and so $\Delta(\lambda)\pi=\pi\Delta(\Lambda)=0$ and $\Delta(\lambda)=0$. As $r\ge1$,
$P\subseteq M$, and $\Delta(\Lef)v=\Delta(\lambda)v=0$ for $v\in P$. Thus
$\Delta(\Lef)\,\rea(y)=0$ for every $y\in\IZ G$, the first assertion of \cref{thm:A}.

\emph{Step 4: the filtration.} Let $y\in\IZ G$ and write $y=\cls X-\cls Y$ with finite $G$-sets
$X$, $Y$ (\cref{sec:defs-burnside}). Since $\rea$ is a ring map with $\rea(\cls X)=\cls{\XS X}$
(\cref{sec:defs-burnside}), $v=\rea(y)=\cls{\Spec\ES X}-\cls{\Spec\ES Y}$, and $\ES X$, $\ES Y$ are
finite-dimensional over $k$ (\cref{sec:defs-equivariant}); since a finite-dimensional algebra gives
a zero-dimensional scheme (\cref{sec:defs-varieties}), $v$ lies in the subgroup $\ZD\subseteq\Kv$
generated by the classes of varieties of dimension at most $0$. Let $\WD\subseteq\Mk$ be the
subgroup generated by the elements $\loc(\cls Z)\Lef^a$ with $\dim Z\le0$ and $a\in\Z$, $a\le0$;
then $\loc(\ZD)\subseteq\WD$ and $\Lef^{-1}\WD\subseteq\WD$. Write
$\Delta=t^m+\sum_{i<m}\Delta_it^i$ and $x=\loc(v)$. Multiplying $\Delta(\Lef)x=0$ by $\Lef^{-m}$
gives $x=-\sum_{i<m}\Delta_i\Lef^{-(m-i)}x$. If $x=\Lef^{-n}z$ with $z\in\WD$, substituting gives
$x=\Lef^{-(n+1)}z'$ with $z'=-\sum_{i<m}\Delta_i\Lef^{-(m-i-1)}z\in\WD$, as $m-i-1\ge0$; starting
from $z=x$, induction gives $x\in\Lef^{-n}\WD$ for every $n\in\N$. For $d\in\Z$ take
$n=\max(d,0)$. A generator $\Lef^{-n}\loc(\cls Z)\Lef^a=\loc(\cls Z)\Lef^{-(n-a)}$ of
$\Lef^{-n}\WD$ is a generator of $\Fil d$ (\cref{def:filtration}, with $n-a$ in place of $n$ and
$e=0$), since $\dim Z\le0\le n-a-d$. Hence $\loc(\rea(y))=x\in\Fil d$ for every $d\in\Z$. Finally,
if $S$, $T$ are finite $G$-sets with $\Z[S]\cong\Z[T]$, then $y=\cls S-\cls T$ lies in $\IZ G$ and
$\rea(y)=\cls{\XS S}-\cls{\XS T}=u$ (\cref{sec:defs-burnside}), so $\Delta(\Lef)u=0$ and
$\loc(u)\in\Fil d$ for every $d\in\Z$, and $\cmap(\loc(u))=0$, as $\cmap(x)=0$ exactly when $x$ lies
in every $\Fil d$ (\cref{sec:defs-varieties}).
\end{proof}

The same argument, run once for an abstract group, gives a polynomial that depends only on the
group and not on the field.

\begin{corollary}\label{cor:uniform-group}
\begin{enumerate}[label=(\alph*)]
\item For every finite group $G$ there is a monic $\Delta_G\in\Z[t]$ with the following property.
Let $k$ be a field, $D/k$ a finite Galois extension, $\phi\colon G\to\Aut_k(D)$ a group isomorphism
and $S$, $T$ finite $G$-sets with $\Z[S]\cong\Z[T]$ as $\Z[G]$-modules, made into
$\Aut_k(D)$-sets by $g\cdot s=\phi^{-1}(g)s$. Then $u=\cls{\XS S}-\cls{\XS T}$ satisfies
$\Delta_G(\Lef)\,u=0$ in $\Kv$ and $\loc(u)\in\Fil d$ for every $d\in\Z$.
\item For every $n\in\N$ there is a monic $\Delta_n\in\Z[t]$ with $\Delta_n(\Lef)\,u=0$ in $\Kv$
for every group $G$ of order $n$ and all $k$, $D$, $\phi$, $S$, $T$ and $u$ as in (a).
\end{enumerate}
\end{corollary}

\begin{proof}
(a) An isomorphism $\phi\colon G\to H$ gives a ring isomorphism $\phi_*\colon\Burn G\to\Burn H$,
$\phi_*(y)(K)=y(\phi^{-1}(K))$, with $\phi_*\cls S=\cls S$ for a $G$-set $S$ made into an $H$-set
through $\phi$; it carries symmetric powers and the orbit classes $c_S$ of $G$-sets to those of the
$H$-sets, and $\Z[S]\cong\Z[T]$ as $\Z[G]$-modules implies the same as $\Z[H]$-modules. Let
$J\subseteq\Burn G[t]$ be the ideal of the $p$ with $\reaL(\phi_*p)=0$ for every field $k$, every
finite Galois $D/k$ and every isomorphism $\phi\colon G\to\Aut_k(D)$. If $\Z[S]\cong\Z[T]$, then
$c_T-c_S\in J$ by \cref{thm:torus}(c). Steps~1 to~3 of the proof of \cref{thm:A}, carried out in
$\Burn G[t]/J$ with $t$ in place of $\Lef$ and the image of $\IZ G$ in place of $P$, give a monic
$\Delta_G$ with $\Delta_G\,y\in J$ for every $y\in\IZ G$. For $y=\cls S-\cls T$ this gives
$\Delta_G(\Lef)\,u=\reaL(\phi_*(\Delta_Gy))=0$, and Step~4 gives the filtration assertion.
(b) The group structures on $\{0,\dots,n-1\}$ are finitely many, and every group of order $n$ is
isomorphic to one of them; let $\Delta_n$ be the product of the polynomials of (a) for these
groups, and compose $\phi$ with such an isomorphism.
\end{proof}

\section{Products of rational and locally integral relations}\label{sec:prod}


This section puts the product of a rational relation and a locally integral relation into the
ideal $\IZ\Gamma$; with \cref{prop:group-order} it supplies the two elements of $\IZ G$ to which
\cref{thm:A} is applied in the proof of \cref{thm:B}. Let $\Gamma$ be a group and
$S_1,T_1,S_2,T_2$ finite $\Gamma$-sets. By the rules for classes in \cref{sec:defs-burnside},
\[
(\cls{S_1}-\cls{T_1})(\cls{S_2}-\cls{T_2})
=\cls{S_1\times S_2\sqcup T_1\times T_2}-\cls{S_1\times T_2\sqcup T_1\times S_2},
\]
so the product lies in $\IZ\Gamma$ as soon as the two disjoint unions have isomorphic permutation
modules over $\Z$. Such an isomorphism is built from one intertwiner for each pair whose
determinants are coprime; the rational hypothesis provides the first intertwiner after clearing
denominators, and the local hypothesis provides the second, with its determinant prime to that of
the first, after lifting its entries orbit by orbit.
Ganz combines integral intertwiners for two distinct primes $p$, $q$ by a B\'ezout identity
$up^a+vq^b=1$ \cite[Lemmas~3.2 and~3.3, pp.~10--12]{Ganz2026monic}, for specific sets built from
$(\Z/p)^2$ and $(\Z/q)^2$; Step~2 below uses the same device for arbitrary equivariant intertwiners
with coprime determinants.

\subsection{Equivariant matrices}\label{sec:prod-matrices}

Let $R$ be a ring and $X$, $Y$ $\Gamma$-sets. A matrix $M\in\mathrm{Mat}_{Y\times X}(R)$ is
\emph{equivariant} if $M(gy,gx)=M(y,x)$ for all $g\in\Gamma$, $y\in Y$, $x\in X$; these are the
matrices $M_c(y,x)=c(\Gamma(y,x))$ for functions $c$ on the set $(Y\times X)/\Gamma$ of orbits of
the diagonal action. Identity matrices, scalar multiples, Kronecker products for the diagonal actions
and block matrices for the actions on disjoint unions of equivariant matrices are equivariant, and
for finite $X$, $Y$, $R[X]\cong R[Y]$ if and only if there are equivariant $M$, $N$ with $MN=1$ and
$NM=1$. For a bijection $e\colon X\to Y$ we write $M^e(y,y')=M(y,e^{-1}y')$, a square matrix
indexed by $Y$. A pair $(X,Y)$ of finite $\Gamma$-sets has a \emph{nonsingular intertwiner} if there
are an equivariant $f\in\mathrm{Mat}_{Y\times X}(\Z)$ and a bijection $e\colon X\to Y$ with
$\det f^e\ne0$.

\begin{proposition}\label{prop:product}
Let $\Gamma$ be a group and $S_1,T_1,S_2,T_2$ finite $\Gamma$-sets such that
$\Zp{p}[S_2]\cong\Zp{p}[T_2]$ for every prime $p$.
\begin{enumerate}[label=(\alph*)]
\item If $(S_1,T_1)$ has a nonsingular intertwiner, then
$(\cls{S_1}-\cls{T_1})(\cls{S_2}-\cls{T_2})\in\IZ\Gamma$.
\item If $\Q[S_1]\cong\Q[T_1]$, then $(\cls{S_1}-\cls{T_1})(\cls{S_2}-\cls{T_2})\in\IZ\Gamma$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: an equivariant adjugate.} Let $R$ be a domain, $X$, $Y$ finite $\Gamma$-sets,
$f\in\mathrm{Mat}_{Y\times X}(R)$ equivariant and $e\colon X\to Y$ a bijection with
$a=\det f^e\ne0$. We show that there is an equivariant $f'\in\mathrm{Mat}_{X\times Y}(R)$ with
$f'f=a\cdot1_X$ and $ff'=a\cdot1_Y$. Put $f'(x,y)=\adj(f^e)(e(x),y)$. As $f(y,x)=f^e(y,e(x))$, the identities
$\adj(f^e)f^e=a\cdot1=f^e\adj(f^e)$ give $f'f=a\cdot1_X$ and $ff'=a\cdot1_Y$.
For $g\in\Gamma$ let $f'_g(x,y)=f'(gx,gy)$. Since $f(y,x')=f(gy,gx')$, we get
$(f'_gf)(x,x')=(f'f)(gx,gx')=a\,\delta_{x,x'}$, so
\[
a\,(f'_g-f')=(f'_g-f')\,ff'=(f'_gf-f'f)\,f'=0,
\]
and $f'_g=f'$ because $R$ is a domain and $a\ne0$.

\emph{Step 2: the B\'ezout matrices.} Let $R$ be a ring, $f\in\mathrm{Mat}_{T_1\times S_1}(R)$,
$f'\in\mathrm{Mat}_{S_1\times T_1}(R)$, $h\in\mathrm{Mat}_{T_2\times S_2}(R)$ and
$h'\in\mathrm{Mat}_{S_2\times T_2}(R)$ equivariant, and $a,b,\alpha,\beta\in R$ with
\[
f'f=a\cdot1,\quad ff'=a\cdot1,\quad h'h=b\cdot1,\quad hh'=b\cdot1,\quad \alpha a+\beta b=1.
\]
We show $R[S_1\times S_2\sqcup T_1\times T_2]\cong R[S_1\times T_2\sqcup T_1\times S_2]$. With rows
indexed by $S_1\times T_2\sqcup T_1\times S_2$ and columns by $S_1\times S_2\sqcup T_1\times T_2$,
and conversely for the second matrix, put
\[
M=\begin{pmatrix}1_{S_1}\otimes h&\alpha\,(f'\otimes1_{T_2})\\ f\otimes1_{S_2}&-\beta\,(1_{T_1}\otimes h')\end{pmatrix},
\qquad
N=\begin{pmatrix}\beta\,(1_{S_1}\otimes h')&\alpha\,(f'\otimes1_{S_2})\\ f\otimes1_{T_2}&-(1_{T_1}\otimes h)\end{pmatrix}.
\]
By the closure properties of \cref{sec:prod-matrices}, $M$ and $N$ are equivariant. Multiplying
blocks by the rule $(P\otimes Q)(P'\otimes Q')=PP'\otimes QQ'$, each diagonal block of $MN$ and of
$NM$ is $\alpha$ times a Kronecker product containing $f'f$ or $ff'$ plus $\beta$ times one containing
$h'h$ or $hh'$, hence equals $(\alpha a+\beta b)\cdot1=1$; for instance the upper left block of $MN$
is $\beta(1\otimes hh')+\alpha(f'f\otimes1)$. Each off-diagonal block is the difference of two equal
terms; for instance the upper right block of $MN$ is
$\alpha(f'\otimes h)-\alpha(f'\otimes h)$. Hence $MN=1$ and $NM=1$, and
$R[S_1\times S_2\sqcup T_1\times T_2]\cong R[S_1\times T_2\sqcup T_1\times S_2]$ by
\cref{sec:prod-matrices}.

\emph{Step 3: determinants of orbit matrices.} Let $X$, $Y$ be finite $\Gamma$-sets. If
$M\in\mathrm{Mat}_{Y\times X}(R)$ and $N\in\mathrm{Mat}_{X\times Y}(R)$ satisfy $MN=1$ over a ring
$R$, then $\det M^e$ is a unit for every bijection $e\colon X\to Y$, since $M^e$ times the matrix
$(y,y')\mapsto N(e^{-1}y,y')$ is $MN=1$. We show:
\begin{enumerate}[label=(\roman*)]
\item if $\Q[X]\cong\Q[Y]$, then $(X,Y)$ has a nonsingular intertwiner;
\item if $\Zp{p}[X]\cong\Zp{p}[Y]$ for every prime $p$, $e\colon X\to Y$ is a bijection and $P$ is
a finite set of primes, there is $c\colon(Y\times X)/\Gamma\to\Z$ such that no $p\in P$ divides
$\det M_c^e$.
\end{enumerate}
For (i), $\card X=\card Y$, as the free $\Q$-modules $\Q[X]$ and $\Q[Y]$ are isomorphic; fix a
bijection $e\colon X\to Y$. Take equivariant mutually inverse matrices over $\Q$ and write the
first as $M_c$. The set of orbits is finite, so there is $b\in\Z\setminus\{0\}$ with
$z(\omega)=b\,c(\omega)\in\Z$ for every orbit $\omega$. Then $M_z$ is an equivariant integral
matrix, and in $\Q$ we have $\det M_z^e=b^{\card Y}\det M_c^e\ne0$, since $\det M_c^e$ is a unit.
For (ii), let $p\in P$. Take equivariant mutually inverse matrices over $\Zp{p}$ and write the
first as $M_{c_p}$. Then $\det M_{c_p}^e$ is a unit of $\Zp{p}$, so its image under the reduction
map $\Zp{p}\to\Fp{p}$, which is $\det M_{\bar c_p}^e$ for the reduction $\bar c_p$ of $c_p$, is not
zero. Distinct primes are coprime, so by the Chinese remainder theorem there is, for every orbit
$\omega$, a $c(\omega)\in\N\subseteq\Z$ whose residue modulo $p$ is $\bar c_p(\omega)$ for all $p\in P$. For $p\in P$ the reduction of $M_c^e$ modulo $p$ is $M_{\bar c_p}^e$, and the determinant
commutes with reduction, so $\det M_c^e\not\equiv0\pmod p$.

\emph{Step 4: proof of (a) and (b).} Let $f\in\mathrm{Mat}_{T_1\times S_1}(\Z)$ and
$e_1\colon S_1\to T_1$ be a nonsingular intertwiner, $a=\det f^{e_1}\ne0$, and let $f'$ be the
matrix of Step~1 for $R=\Z$. As $\Zp{2}$ is a nonzero ring and $\Zp{2}[S_2]\cong\Zp{2}[T_2]$, the
free modules have equal rank, so $\card{S_2}=\card{T_2}$; fix a bijection $e_2\colon S_2\to T_2$.
Let $P$ be the set of prime factors of $2\lvert a\rvert\ne0$; it contains $2$. Step~3(ii) gives an
equivariant $h=M_c\in\mathrm{Mat}_{T_2\times S_2}(\Z)$ such that no $p\in P$ divides
$b=\det h^{e_2}$. As $2\nmid b$, $b\ne0$, and Step~1 gives an equivariant $h'$ with $h'h=b\cdot1$
and $hh'=b\cdot1$. A prime dividing both $a$ and $b$ would divide $2\lvert a\rvert$, hence lie in $P$;
so $a$ and $b$ are coprime and $\alpha a+\beta b=1$ for some $\alpha,\beta\in\Z$. Step~2 gives
$\Z[S_1\times S_2\sqcup T_1\times T_2]\cong\Z[S_1\times T_2\sqcup T_1\times S_2]$, so the difference
of the classes of these two sets lies in $\IZ\Gamma$, and by the identity at the beginning of this
section it equals $(\cls{S_1}-\cls{T_1})(\cls{S_2}-\cls{T_2})$. This proves (a), and (b) follows
from (a) and Step~3(i).
\end{proof}

\section{Cyclic marks and the proof of Theorem B}\label{sec:cyclic}


Theorem~\ref{thm:B}(b),(d) concern $\card G\cdot u'$ for a pair $(S',T')$ that is only locally
integral. By \cref{prop:product}(b) it suffices to find finite $G$-sets $N$, $P$ with
$\Q[N]\cong\Q[P]$ and $(\cls N-\cls P)\,y=\card G\cdot y$ for $y=\cls{S'}-\cls{T'}$. At a cyclic
subgroup $\langle g\rangle$ the mark of $y$ is a difference of traces of $g$, so it vanishes as soon
as some ring of characteristic $0$ sees the isomorphism, and over $\Q$ these marks decide the
permutation module. The trace argument alone gives no information at noncyclic subgroups, but a
noncyclic subgroup $H$ fixes no coset of a cyclic subgroup. A signed sum of cyclic coset sets,
weighted by a M\"obius function on the cyclic subgroups and corrected by $\card G$ points, therefore
has marks $0$ at every $\langle g\rangle$ and $\card G$ at every noncyclic $H$. In this section
$\Gamma$ is a group.

\begin{proposition}\label{prop:group-order}
Let $\Gamma$ be a finite group and $S$, $T$ finite $\Gamma$-sets with $\Zp p[S]\cong\Zp p[T]$ for
every prime $p$. Then $\card\Gamma\cdot(\cls S-\cls T)\in\IZ\Gamma$.
\end{proposition}

\begin{proof}
\emph{Step 1: the weights.} As $\Sub(\Gamma)$ is finite, a function $\mob\colon\Sub(\Gamma)\to\Z$
is defined by downward recursion: $\mob(C)=1-\sum_{C'>C}\mob(C')$ if $C$ is cyclic and $\mob(C)=0$
otherwise. Thus $\sum_{C'\ge C}\mob(C')=1$ for cyclic $C$, and since $h\in C'$ if and only if
$\langle h\rangle\le C'$,
\[
\textstyle\sum_{C'\ni h}\mob(C')=1\qquad\text{for every }h\in\Gamma.
\]

\emph{Step 2: marks at cyclic subgroups.} A point fixed by $g$ is fixed by every power of $g$, so
the mark of a $\Gamma$-set at $\langle g\rangle$ is the number of its points fixed by $g$. For
$C\le\Gamma$ and $g,z\in\Gamma$, $g$ fixes the coset $zC$ if and only if $z^{-1}gz\in C$. The map
$z\mapsto zC$ sends $\{z\in\Gamma:z^{-1}gz\in C\}$ onto the set of cosets fixed by $g$, and its
fibres are cosets of $C$, so $\card C\cdot\mks{\Gamma/C}{\langle g\rangle}
=\card{\{z\in\Gamma:z^{-1}gz\in C\}}$. Exchanging the sums and applying Step~1 to $h=z^{-1}gz$,
\[
\sum_{C\le\Gamma}\mob(C)\,\card C\,\mks{\Gamma/C}{\langle g\rangle}
=\sum_{z\in\Gamma}\ \sum_{C\ni z^{-1}gz}\mob(C)=\card\Gamma .
\]

\emph{Step 3: marks at noncyclic subgroups.} Let $C$ be cyclic and $H$ not cyclic. If $H$ fixed a
coset $zC$, then $z^{-1}hz\in C$ for every $h\in H$ by Step~2, so $h\mapsto z^{-1}hz$ would be an
injective homomorphism $H\to C$, and $H$ would be cyclic. Hence $\mks{\Gamma/C}H=0$, and since
$\mob$ vanishes on noncyclic subgroups, $\sum_C\mob(C)\card C\,\mks{\Gamma/C}H=0$.

\emph{Step 4: the signed coset sums.} For $n\colon\Sub(\Gamma)\to\N$ the $\Gamma$-set
$\bigsqcup_C\bigsqcup_{i<n(C)}\Gamma/C$ has marks $\sum_Cn(C)\,\varphi_{\Gamma/C}$, as marks add
over finite disjoint unions. Write $m^+=\max(m,0)$ and $m^-=\max(-m,0)$, so that $m^--m^+=-m$. Let
$P$ be this set for $n(C)=\card C\,\mob(C)^+$, and $N$ the disjoint union of $\card\Gamma$ copies
of the point $\Gamma/\Gamma$ with this set for $n(C)=\card C\,\mob(C)^-$. Then for every
$H\le\Gamma$
\[
\mks NH-\mks PH=\card\Gamma-\sum_{C\le\Gamma}\mob(C)\,\card C\,\mks{\Gamma/C}H .
\]
At $H=\langle g\rangle$ this is $0$ by Step~2, so $N$ and $P$ have equally many points fixed by
$g$, for every $g\in\Gamma$. Now let $y\in\Burn\Gamma$ with $y(\langle g\rangle)=0$ for every $g$.
Then $(\cls N-\cls P)\,y=\card\Gamma\cdot y$, since both sides have the same mark at every $H$: at a
cyclic $H=\langle g\rangle$ both marks are $0$, and at a noncyclic $H$ the mark of $\cls N-\cls P$
is $\card\Gamma$ by Step~3.

\emph{Step 5: conclusion.} Let $y=\cls S-\cls T$. For a finite $\Gamma$-set $X$, a ring $R$ and
$g\in\Gamma$, the trace of the map $e_x\mapsto e_{gx}$ on $R[X]$ is the number of points of $X$
fixed by $g$, times $1_R$, and an equivariant isomorphism $R[X]\cong R[Y]$ conjugates these maps
into each other. As $\Zp2$ has characteristic $0$, $n\mapsto n\cdot1$ is injective on $\N$, so
$\Zp2[S]\cong\Zp2[T]$ gives
$y(\langle g\rangle)=\card{S^{\langle g\rangle}}-\card{T^{\langle g\rangle}}=0$ for every $g$. By
standard character theory, two representations of a finite group on finite-dimensional vector
spaces over a field of characteristic $0$ with equal traces at every element are isomorphic; so
Step~4 gives $\Q[N]\cong\Q[P]$, and \cref{prop:product}(b) for the sets $N,P,S,T$ gives
$(\cls N-\cls P)\,y\in\IZ\Gamma$. By Step~4 this element is $\card\Gamma\cdot y$.
\end{proof}

By Steps~2 to~4, $\cls N-\cls P$ has mark $0$ at every cyclic subgroup and $\card\Gamma$ at every
other subgroup. Boltje considers the idempotent $e$ of $\Q\otimes\Burn\Gamma$ carried by the cyclic
subgroups and shows that the least positive integer $d$ with $de\in\Burn\Gamma$ is the Artin
exponent of $\Gamma$ \cite[Theorem~(3.17)(b), p.~57, and Remark~(3.19), p.~58]{Boltje1990}.

\subsection{Proof of Theorem~\ref{thm:B}}\label{sec:cyclic-proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
As $D/k$ is finite, $G$ is finite. Let $\Delta\in\Z[t]$ be the monic polynomial of
Theorem~\ref{thm:A} for $D/k$, chosen before any element of $\IZ G$. By \cref{prop:product}(b),
$y_1=(\cls S-\cls T)(\cls{S'}-\cls{T'})\in\IZ G$, and by \cref{prop:group-order},
$y_2=\card G\cdot(\cls{S'}-\cls{T'})\in\IZ G$. Since $\rea$ is a ring map with
$\rea(\cls X)=\cls{\XS X}$ (\cref{sec:defs-burnside}), $\rea(y_1)=uu'$ and
$\rea(y_2)=\card G\cdot u'$, where the integer multiple by $\card G$ is the natural multiple.
Theorem~\ref{thm:A} gives $\Delta(\Lef)\,uu'=0$ and $\Delta(\Lef)(\card G\cdot u')=0$, which are
(a) and (b) with $\Delta_1=\Delta_2=\Delta$, and puts $\loc(uu')$ and $\loc(\card G\cdot u')$ in
$\Fil d$ for every $d\in\Z$, so (c) and (d) follow, as $\cmap(x)=0$ when $x$ lies in every
$\Fil d$ (\cref{sec:defs-varieties}).

It remains to prove (e), (f) and the last sentence of the theorem, which concern $(S',T')$ alone. Parts (b) and (d) do not involve $(S,T)$, and they
apply with $(S,T)=(S',S')$, for which $\Q[S']\cong\Q[S']$ holds trivially; so they hold under the
local hypothesis alone. As $\loc$ and $\cmap$ are additive,
$\cmap(\loc(\card G\cdot u'))=\card G\cdot\cmap(\loc(u'))$, so (d) gives
$\card G\cdot\cmap(\loc(u'))=0$ in $\Mhat$. For (f), put $x=\cmap(\loc(u'))$ and $n=\card G\ge1$; in
$\Mhat\otimes_\Z\Q$,
\[
x\otimes1=x\otimes\bigl(n\cdot\tfrac1n\bigr)=(n\cdot x)\otimes\tfrac1n=0 .
\]
For (e), Step~5 of the proof of \cref{prop:group-order}, applied over $\Zp2$, shows that
$S'$ and $T'$ have equally many points fixed by every $g\in G$, and character theory over $\Q$ gives
$\Q[S']\cong\Q[T']$. Parts (a) and (c) for the quadruple $(S',T',S',T')$ then give a monic
$\Delta$ with $\Delta(\Lef)\,u'^2=0$ and $\cmap(\loc(u'^2))=0$, as $u'u'=u'^2$.
\end{proof}

\begin{corollary}\label{cor:finite-primes}
Let $k$ be a field, $D/k$ a finite Galois extension and $G=\Aut_k(D)$, and for finite $G$-sets
$S,T,S',T'$ put $u=\cls{\XS S}-\cls{\XS T}$ and $u'=\cls{\XS{S'}}-\cls{\XS{T'}}$.
\begin{enumerate}[label=(\alph*)]
\item For finite $G$-sets $S$, $T$ with $\Q[S]\cong\Q[T]$ there is a finite set $\Pi$ of primes
with $2\in\Pi$ such that for all finite $G$-sets $S'$, $T'$ with $\Zp p[S']\cong\Zp p[T']$ for every
$p\in\Pi$ there is a monic $\Delta\in\Z[t]$ with $\Delta(\Lef)\,(uu')=0$ in $\Kv$, and
$\cmap(\loc(uu'))=0$ in $\Mhat$.
\item There is a finite set $\Pi_G$ of primes with $2\in\Pi_G$ such that for all finite $G$-sets
$S'$, $T'$ with $\Zp p[S']\cong\Zp p[T']$ for every $p\in\Pi_G$ there is a monic $\Delta\in\Z[t]$
with $\Delta(\Lef)\,(\card G\cdot u')=0$ in $\Kv$, and $\cmap(\loc(\card G\cdot u'))=0$ and
$\card G\cdot\cmap(\loc(u'))=0$ in $\Mhat$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $a\ne0$ be the determinant of a nonsingular intertwiner of $(S,T)$ (Step~3(i) of the proof
of \cref{prop:product}) and $\Pi$ the set of prime factors of $2\lvert a\rvert$. The proof of
Step~3(ii) uses $\Zp p[S']\cong\Zp p[T']$ only for $p\in\Pi$, so Step~4 gives
$(\cls S-\cls T)(\cls{S'}-\cls{T'})\in\IZ G$ under the hypothesis of (a), and \cref{thm:A} gives
the assertions as in the proof of \cref{thm:B}. (b) Let $\Pi_G$ be the set obtained as in (a) for
the pair $N$, $P$ of Step~4 of the proof of \cref{prop:group-order}, which depends only on $G$.
Step~5 of that proof uses the local hypothesis only at $p=2\in\Pi_G$, and the membership of
$(\cls N-\cls P)(\cls{S'}-\cls{T'})$ in $\IZ G$ only at the primes of $\Pi_G$; so
$\card G\cdot(\cls{S'}-\cls{T'})\in\IZ G$, and \cref{thm:A} gives the assertions as in the proof
of \cref{thm:B}.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item How small can the degree of a monic polynomial $\Delta$ as in \cref{thm:A} be chosen, as a
function of the group $G$, and are there effective asymptotic bounds for it in terms of
$\card G$?
\item For which finite $G$-sets $S,T$ with $\Z[S]\cong\Z[T]$ is there an $m\in\N$ with
$\Lef^m(\cls{\XS S}-\cls{\XS T})=0$ in $\Kv$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:A,thm:B,cor:uniform-group,cor:finite-primes} they are declarations of batch \texttt{B0081} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake project
\texttt{papers/P0034/lean} of \cite{li2026math}; for all other numbered statements they are
declarations of batch \texttt{B0081}.
A path such as \texttt{B0081/Statements/Main.lean} denotes the file
\path{batches/B0081/B0081/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0081}, and the names in it are relative to the namespace \texttt{B0081}. A path such as
\texttt{P0034/Theorems.lean} denotes the file \path{papers/P0034/lean/P0034/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0034}. Both projects
build against Mathlib at the commit \texttt{fc4f59e5} recorded in
\path{papers/P0034/lean/lake-manifest.json}, which is also the commit of Mathlib required by batch
\texttt{B0081}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:A}] \path{thm_uniform}, \path{thm_monic_relation}, \path{cor_uniform}, \path{cor_completion_relation}, \path{Statements.MonicRelation}, \path{R0182}, \path{exists_monic_forall_integralDifferences}, \path{monic_relation}, \path{exists_monic_mul_realizedDifferences}, \path{realizedDifferences}, \path{realizedDifferences_fg}, \path{isNoetherian_burnsideRing}, \path{lefschetzClass_pow_mul_mem}, \path{aeval_restrict_apply}, \path{mul_mem_of_mem_span}, \path{exists_monic_of_forall_mem_span}, \path{eq_neg_sum_of_aeval_mul_eq_zero}, \path{zeroDimensionalClasses}, \path{specClass_mem_zeroDimensionalClasses}, \path{unitPower}, \path{unitPower_add}, \path{unitPower_zero}, \path{unitPower_pow}, \path{unitPower_one}, \path{weightedZeroDimensionalClasses}, \path{unitPower_mul_mem}, \path{unitPower_pow_mul_mem}, \path{algebraMap_mem_weightedZeroDimensionalClasses}, \path{unitPower_pow_mul_mem_dimensionFiltration}, \path{mem_dimensionFiltration_of_monic}, \path{completionMap_eq_zero_iff}, \path{card_eq_of_isomorphicPermutationModules}, \path{exists_eq_burnsideClass_sub}, \path{sub_mem_integralDifferences}, \path{realization_sub}, in \path{P0034/Theorems.lean}, \path{P0034/Corollaries.lean}, \path{B0081/Statements/Main.lean}, \path{B0081/Verify.lean}, \path{B0081/Monic/Relation.lean}, \path{B0081/Monic/Integrality.lean}, \path{B0081/Variety/Filtration.lean}, \path{B0081/Permutation/Basic.lean}, \path{B0081/Burnside/Basic.lean}, \path{B0081/Burnside/Ideal.lean}, \path{B0081/Burnside/Realization.lean}
\item[\cref{thm:B}] \path{thm_rational_local}, \path{cor_square}, \path{cor_local_only}, \path{cor_card_smul_completion}, \path{cor_rational_completion}, \path{cor_rat_of_padic}, \path{tmul_one_eq_zero_of_nsmul_eq_zero}, \path{Statements.RationalAndLocalEquivalence}, \path{R0183}, \path{rational_and_local_equivalence}, \path{mul_mem_integralDifferences_of_rat}, \path{card_smul_mem_integralDifferences}, \path{exists_monic_forall_integralDifferences}, \path{realization_sub}, \path{completionMap_eq_zero_iff}, \path{marks_zpowers}, \path{trace_permutation}, \path{card_fixedBy_eq_of_isomorphicPermutationModules}, \path{isomorphicPermutationModules_iff}, \path{IsomorphicPermutationModules.refl}, \path{nonempty_equiv_of_character_eq}, \path{character_eq_add}, \path{equivOfIsCompl}, \path{apply_prodEquivOfIsCompl}, \path{coe_toRepresentation_apply}, \path{isCompl_toSubmodule}, \path{character_ofMulAction}, \path{isomorphicPermutationModules_of_card_fixedBy_eq}, in \path{P0034/Theorems.lean}, \path{P0034/Corollaries.lean}, \path{B0081/Statements/Main.lean}, \path{B0081/Verify.lean}, \path{B0081/RationalAndLocal.lean}, \path{B0081/Monic/Relation.lean}, \path{B0081/Burnside/Realization.lean}, \path{B0081/Variety/Filtration.lean}, \path{B0081/Burnside/Trace.lean}, \path{B0081/Permutation/Basic.lean}, \path{B0081/Permutation/Rational.lean}
\item[\cref{def:filtration}] \path{dimensionFiltration}, \path{dimensionFiltration_antitone}, \path{dimensionCompletion}, \path{completionMap}, in \path{B0081/Statements/Main.lean}
\item[\cref{lem:ideal}] \path{integralDifferences}, \path{sub_mem_integralDifferences}, \path{IsomorphicPermutationModules.refl}, \path{IsomorphicPermutationModules.symm}, \path{isomorphicPermutationModules_sum}, \path{isomorphicPermutationModules_prod_left}, in \path{B0081/Burnside/Ideal.lean}, \path{B0081/Permutation/Basic.lean}
\item[\cref{prop:orbit-class}] \path{eq_of_map_markHom_eq}, \path{eq_of_natCast_mul_map_markHom_eq}, \path{natCard_mul_map_eq_orbitClassMark}, \path{exists_orbitClass}, \path{orbitClass}, \path{orbitClass_spec}, \path{orbitClass_recursion}, \path{orbitClass_top_map_markHom}, \path{orbitClassMark}, \path{markHom_apply}, \path{stabilizerIn}, \path{isStable_stabilizerIn}, \path{compl_smul_finset}, \path{conj_mul_inv_smul}, \path{conj_smul_le_iff}, \path{orbitClassMark_conj}, \path{stabilizerIn_smul}, \path{strictSupersets}, \path{orbitRep}, \path{orbitRep_mem_orbit}, \path{orbitRep_eq_iff}, \path{orbitReps}, \path{smul_mem_strictSupersets}, \path{sum_strictSupersets_eq}, \path{card_orbit_mul_card_stabilizerIn}, \path{isStable_union}, \path{orbitRep_mem_strictSupersets}, \path{pow_eq_orbitPolynomial_add_sum}, \path{card_compl_lt_of_mem_orbitReps}, \path{mem_conj_inv_iff}, \path{conj_inv_le_iff}, \path{mem_fixedPoints_quotient_iff}, \path{card_conj_inv_le}, \path{orbitFinset}, \path{mem_orbitFinset}, \path{self_mem_orbitFinset}, \path{orbitFinset_eq}, \path{smul_finset_eq_of_isStable}, \path{le_stabilizer_iff_isStable}, \path{isStable_compl}, \path{isStable_sdiff}, \path{orbitFinset_subset}, \path{biUnion_image_orbitFinset}, \path{disjoint_orbitFinset}, \path{card_eq_sum_card_orbitFinset}, \path{orbitPolynomial_empty}, \path{image_orbitFinset_biUnion}, \path{pow_card_eq_sum_orbitPolynomial}, \path{mem_orbit_conj_iff}, \path{orbitFinset_conj}, \path{orbitPolynomial_conj}, \path{isStable_orbitFinset}, \path{eq_of_markHom_eq}, \path{coe_burnsideClass}, in \path{B0081/Burnside/OrbitClass.lean}, \path{B0081/Burnside/OrbitPolynomial.lean}, \path{B0081/Burnside/SymmetricPower.lean}, \path{B0081/Burnside/Ideal.lean}, \path{B0081/Burnside/Basic.lean}
\item[\cref{thm:torus}] \path{realizationEval_orbitClass}, \path{realizationEval_orbitClass_top}, \path{realizationEval_orbitClass_eq}, \path{isStable_top_empty}, \path{single_laurentVariable_zpow_mem}, \path{single_one_mem_laurentSupported_empty}, \path{laurentSupported_empty}, \path{latticeEquiv}, \path{latticeEquiv_latticeAction}, \path{laurentEquiv}, \path{laurentEquiv_laurentRingHom}, \path{torusEquiv}, \path{polynomialRingHom}, \path{polynomialRingHom_apply}, \path{polynomialRingHom_X}, \path{polynomialRingHom_C}, \path{polynomialRingHom_mul}, \path{polynomialRingHom_one}, \path{polynomialAction}, \path{polynomialAction_apply}, \path{isSemilinear_polynomialAction}, \path{polynomialInvariants}, \path{specClass_equivariantMaps_quotient}, \path{nonempty_polynomialInvariants_equiv}, \path{finiteType_polynomialInvariants}, \path{specClass_polynomialInvariants}, \path{specClass_polynomialInvariants_eq_realizationEval}, \path{linearPart}, \path{polynomialRingHom_mem_linearPart}, \path{linearPart_le_supported}, \path{finrank_linearPart}, \path{exists_basis_linearPart}, \path{specClass_polynomialInvariants_eq_torusClass}, \path{esymmInvariant_eq_zero}, \path{esymmInvariant_zero}, \path{strataInvariantIdeal_zero}, \path{strataInvariantIdeal_succ}, \path{strataInvariantIdeal_eq_top}, \path{specClass_quotient_strataInvariantIdeal}, \path{specClass_quotient_eq_sum}, \path{specClass_polynomialInvariants_eq_sum}, \path{strataReps_zero}, \path{orbitReps_eq_biUnion}, \path{sum_strataReps_eq}, \path{coordinateRestriction}, \path{coordinateRestriction_X}, \path{sub_coordinateRestriction_mem}, \path{coordinateRestriction_mem_supported}, \path{coordinateRestriction_eq_self}, \path{coordinateRestriction_prod_X}, \path{esymmOn}, \path{coordinateRestriction_esymmOn}, \path{esymmOn_eq_zero}, \path{esymmOn_card}, \path{esymmOn_zero}, \path{sub_esymmOn_mem}, \path{esymmOn_mem_supported}, \path{polynomialRingHom_prod_X}, \path{polynomialRingHom_esymmOn}, \path{torusRestriction}, \path{torusRestriction_X}, \path{torusRestriction_eq_zero_iff}, \path{torusRestriction_polynomialRingHom}, \path{torusRestriction_prod_X}, \path{torusRestriction_mem_laurentSupported}, \path{strata}, \path{mem_strata}, \path{compl_eq_sdiff_of_mem_strata}, \path{card_compl_of_mem_strata}, \path{le_card_compl_of_mem_strata}, \path{torusRestriction_esymmOn_of_mem_strata}, \path{torusRestriction_esymmOn_eq_zero}, \path{torusRestriction_esymmOn_eq_prod}, \path{torusRestriction_prod_compl_eq_zero}, \path{torusRestriction_prod_compl_self}, \path{prod_compl_mem_supported}, \path{strataIdeal}, \path{card_eq_of_isPrime}, \path{mem_of_isPrime}, \path{exists_pow_mul_mem_strataIdeal}, \path{exists_mul_pow_eq_torusRestriction}, \path{exists_mul_pow_eq_torusRestriction_strata}, \path{polynomialRingHom_mem_supported}, \path{mem_span_polynomialInvariants}, \path{esymmInvariant}, \path{constantInvariant}, \path{strataInvariantIdeal}, \path{smul_mem_strata}, \path{stratumInvariants}, \path{stratumMap}, \path{stratumMap_apply}, \path{stratumMap_strataInvariantIdeal}, \path{stratumUnitInverse}, \path{stratumMap_mul_stratumUnitInverse}, \path{isUnit_stratumMap}, \path{stratumRing}, \path{stratumQuotientMap}, \path{stratumLocalizationMap}, \path{stratumRingMap}, \path{stratumLocalizationMap_stratumRingMap}, \path{stratumLocalizationMap_invSelf}, \path{subsetFunctionAction}, \path{subsetFunctionAction_apply}, \path{isSemilinear_subsetFunctionAction}, \path{extendByZero}, \path{extendByZero_injective}, \path{extendByZero_add}, \path{extendByZero_smul}, \path{extendByZero_mem_invariants}, \path{stratumLocalizationMap_surjective}, \path{coordinateRestriction_mem_span}, \path{mem_strataInvariantIdeal_of_mem}, \path{ker_stratumLocalizationMap_le}, \path{exists_smul_eq_orbitRep}, \path{orbitElement}, \path{orbitElement_mem}, \path{orbitElement_smul}, \path{orbitRep_orbitRep}, \path{orbitRep_smul}, \path{orbitRep_eq_self_of_isStable}, \path{stabilizerIn_eq_of_isStable}, \path{strataReps}, \path{orbitRep_mem_strata}, \path{mem_strata_of_mem_strataReps}, \path{orbitRep_eq_self_of_mem_strataReps}, \path{stratumProduct}, \path{stratumProjection}, \path{shapiroMap}, \path{shapiroMap_apply}, \path{eq_laurentRingHom_orbitElement}, \path{shapiroMap_injective}, \path{shapiroMap_surjective}, \path{shapiroEquiv}, \path{finiteType_stratumInvariants}, \path{finiteType_stratumProduct}, \path{finiteType_torusInvariants}, \path{torusClass}, \path{torusClass_eq}, \path{specClass_stratumRing}, \path{laurentRingHom_mem_laurentSupported}, \path{toLaurent_injective}, \path{isStable_stabilizerIn}, in \path{B0081/Torus/ClassFormula.lean}, \path{B0081/Torus/Isomorphism.lean}, \path{B0081/Torus/AffineSpace.lean}, \path{B0081/Torus/Restriction.lean}, \path{B0081/Torus/Stratum.lean}, \path{B0081/Torus/Shapiro.lean}, \path{B0081/Torus/Laurent.lean}, \path{B0081/Burnside/OrbitClass.lean}
\item[\cref{prop:symmetric-powers}] \path{isomorphicPermutationModules_monomialsOfDegree}, \path{exists_eq_single_of_degree_eq_one}, \path{monomialsOfDegreeOneEquiv}, \path{monomialsOfDegreeOneEquiv_smul}, \path{linearForm}, \path{linearForm_single}, \path{isHomogeneous_linearForm}, \path{substitution}, \path{substitution_X}, \path{substitution_linearForm}, \path{substitution_comp}, \path{substitution_id}, \path{isHomogeneous_substitution}, \path{rename_linearForm}, \path{substitution_rename}, \path{monomialMap}, \path{monomialMap_single}, \path{monomialMap_injective}, \path{range_monomialMap}, \path{monomialMap_lmapDomain}, \path{isomorphicPermutationModules_iff}, in \path{B0081/Permutation/Symmetric.lean}, \path{B0081/Permutation/Basic.lean}
\item[\cref{lem:coefficients}] \path{symmetricPowerClass}, \path{symmetricPowerClass_zero}, \path{symmetricPowerClass_one}, \path{orbitCoefficient}, \path{markHom_orbitCoefficient}, \path{sum_orbitCoefficient_mul}, \path{orbitCoefficient_zero}, \path{orbitCoefficient_eq}, \path{orbitCoefficient_one}, \path{coeff_orbitClass}, \path{coeff_orbitClass_eq_zero}, \path{isStable_orbitFinset}, \path{image_orbitFinset_eq_insert}, \path{orbitFinset_notMem_image}, \path{reflectedOrbitPolynomial_empty}, \path{reflectedOrbitPolynomial_eq}, \path{orbitPolynomial_eq}, \path{card_eq_card_orbitFinset_add}, \path{IsStable.induction}, \path{natDegree_orbitPolynomial_le}, \path{reflect_orbitPolynomial}, \path{invariantFunctions}, \path{mem_invariantFunctions}, \path{indicatorFunction}, \path{sum_indicatorFunction}, \path{card_invariantFunctions}, \path{invariantSeries}, \path{invariantSeries_empty}, \path{one_sub_mul_invariantSeries}, \path{reflectedOrbitPolynomial_mul_invariantSeries}, \path{marks_monomialsOfDegree}, \path{sum_coeff_reflect_mul_marks}, \path{orbitClass_top_map_markHom}, \path{burnsideClass_unique}, \path{burnsideClass_congr}, \path{eq_of_markHom_eq}, in \path{B0081/Monic/Relation.lean}, \path{B0081/Burnside/SymmetricPower.lean}, \path{B0081/Burnside/OrbitClass.lean}, \path{B0081/Burnside/Basic.lean}, \path{B0081/Burnside/Ideal.lean}
\item[\cref{prop:coefficient-differences}] \path{orbitCoefficient_sub_mem}, \path{orbitCoefficient_zero}, \path{orbitCoefficient_eq}, \path{isomorphicPermutationModules_monomialsOfDegree}, \path{sub_mem_integralDifferences}, in \path{B0081/Monic/Relation.lean}, \path{B0081/Permutation/Symmetric.lean}, \path{B0081/Burnside/Ideal.lean}
\item[\cref{cor:uniform-group}] \path{cor_uniform_group}, \path{cor_uniform_card}, \path{exists_monic_uniform}, \path{uniformRelations}, \path{mem_uniformRelations}, \path{orbitClass_sub_mem_uniformRelations}, \path{transferHom}, \path{transferHom_burnsideClass}, \path{marks_eq_comap}, \path{isomorphicPermutationModules_transfer}, \path{transferHom_symmetricPowerClass}, \path{transferHom_orbitCoefficient}, \path{map_transferHom_orbitClass}, \path{map_aeval_int}, \path{map_aeval_mul_eq_zero}, \path{orderCarrier}, \path{exists_monic_of_forall_mem_span}, \path{orbitCoefficient_zero}, \path{orbitCoefficient_one}, \path{orbitCoefficient_sub_mem}, \path{coeff_orbitClass}, \path{coeff_orbitClass_eq_zero}, \path{realizationEval_orbitClass_eq}, \path{specClass_mem_zeroDimensionalClasses}, \path{mem_dimensionFiltration_of_monic}, in \path{P0034/Uniform.lean}, \path{B0081/Monic/Integrality.lean}, \path{B0081/Monic/Relation.lean}, \path{B0081/Torus/ClassFormula.lean}, \path{B0081/Variety/Filtration.lean}
\item[\cref{prop:product}] \path{mul_mem_integralDifferences}, \path{isUnit_det_of_mul_eq_one}, \path{exists_orbitMatrix_det_not_dvd}, \path{hasNonsingularIntertwiner_of_rat}, \path{exists_equivariant_mul_eq_smul_one}, \path{isomorphicPermutationModules_of_bezout}, \path{mul_mem_integralDifferences_of_rat}, \path{card_eq_of_isomorphicPermutationModules}, \path{sub_mem_integralDifferences}, \path{burnsideClass_sum}, \path{burnsideClass_prod}, in \path{B0081/Permutation/Determinant.lean}, \path{B0081/Permutation/Matrix.lean}, \path{B0081/RationalAndLocal.lean}, \path{B0081/Permutation/Basic.lean}, \path{B0081/Burnside/Ideal.lean}, \path{B0081/Burnside/Basic.lean}
\item[\cref{prop:group-order}] \path{card_smul_mem_integralDifferences}, \path{cyclicMobius}, \path{cyclicMobius_eq}, \path{sum_cyclicMobius}, \path{sum_cyclicMobius_mem}, \path{smul_mk_eq_iff}, \path{card_mul_marks_quotient}, \path{sum_cyclicMobius_mul_marks}, \path{marks_quotient_eq_zero}, \path{marks_sigma}, \path{cosetSum}, \path{marks_cosetSum}, \path{positiveCosets}, \path{negativeCosets}, \path{marks_negativeCosets_sub}, \path{card_fixedBy_negativeCosets}, \path{sub_mul_eq_card_smul}, \path{marks_zpowers}, \path{trace_permutation}, \path{card_fixedBy_eq_of_isomorphicPermutationModules}, \path{nonempty_equiv_of_character_eq}, \path{character_eq_add}, \path{equivOfIsCompl}, \path{apply_prodEquivOfIsCompl}, \path{coe_toRepresentation_apply}, \path{isCompl_toSubmodule}, \path{character_ofMulAction}, \path{isomorphicPermutationModules_of_card_fixedBy_eq}, \path{isomorphicPermutationModules_iff}, \path{mul_mem_integralDifferences}, \path{hasNonsingularIntertwiner_of_rat}, \path{exists_le_stabilizer_of_marks_pos}, \path{marks_sum}, \path{marks_unique}, \path{eq_of_markHom_eq}, in \path{B0081/RationalAndLocal.lean}, \path{B0081/Burnside/Cyclic.lean}, \path{B0081/Burnside/Trace.lean}, \path{B0081/Permutation/Rational.lean}, \path{B0081/Permutation/Basic.lean}, \path{B0081/Permutation/Determinant.lean}, \path{B0081/Burnside/Basic.lean}, \path{B0081/Burnside/Ideal.lean}
\item[\cref{cor:finite-primes}] \path{cor_finite_primes_relation}, \path{cor_finite_primes_card_relation}, \path{cor_finite_primes}, \path{cor_finite_primes_card}, \path{exists_orbitMatrix_det_not_dvd_of_mem}, \path{hasNonsingularIntertwiner_of_rat}, \path{isUnit_det_of_mul_eq_one}, \path{exists_eq_orbitMatrix}, \path{exists_equivariant_mul_eq_smul_one}, \path{isomorphicPermutationModules_of_bezout}, \path{exists_matrix_of_isomorphicPermutationModules}, \path{sub_mul_eq_card_smul}, \path{card_fixedBy_negativeCosets}, \path{isomorphicPermutationModules_of_card_fixedBy_eq}, \path{marks_zpowers}, \path{card_fixedBy_eq_of_isomorphicPermutationModules}, \path{exists_monic_forall_integralDifferences}, \path{realization_sub}, \path{completionMap_eq_zero_iff}, in \path{P0034/FinitePrimes.lean}, \path{B0081/Permutation/Determinant.lean}, \path{B0081/Permutation/Matrix.lean}, \path{B0081/Burnside/Cyclic.lean}, \path{B0081/Permutation/Rational.lean}, \path{B0081/Burnside/Trace.lean}, \path{B0081/Monic/Relation.lean}, \path{B0081/Burnside/Realization.lean}, \path{B0081/Variety/Filtration.lean}
\end{itemize}
\end{small}

\end{document}